\documentclass[11pt,a4paper]{article}

\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=239mm,headheight=14pt,headsep=7mm,footskip=11mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype,tikz,fancyhdr}
\definecolor{ink}{HTML}{172F4D}
\definecolor{lagoon}{HTML}{006663}
\definecolor{rust}{HTML}{AC412A}
\usepackage[unicode=true,colorlinks=true,linkcolor=lagoon,citecolor=lagoon,urlcolor=lagoon]{hyperref}
\hypersetup{pdfauthor={Yusuke Watanabe},
pdftitle={Phase Selection and Higher \unichar{"2113}\unichar{"00B2}-Betti Numbers in Ising-Weighted Graph Covers},
pdfsubject={Random graph covers, ferromagnetic Ising models and measured equivalence relations}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{mainthm}{Theorem}

\theoremstyle{definition}
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{example}[theorem]{Example}
\newcommand{\PP}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\X}{\mathcal X}
\newcommand{\Rel}{\mathcal R}
\newcommand{\Ext}{\mathcal E}
\newcommand{\eps}{\varepsilon}
\newcommand{\one}{\mathbf 1}

\newcommand{\all}{\mathrm{all}}

\newcommand{\cost}{\operatorname{cost}}
\newcommand{\Cov}{\operatorname{Cov}}

\newcommand{\atanh}{\operatorname{atanh}}

\newcommand{\cB}{\mathcal B}

\newcommand{\cS}{\mathcal S}
\newcommand{\cC}{\mathcal C}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}Phase Selection and Higher $\ell^2$-Betti Numbers\\[4pt]
in Ising-Weighted Graph Covers\par}
\vspace{3mm}
{\large Yusuke Watanabe}
\end{center}
\begin{abstract}
Local limits of connected graph covers can realize arbitrary sequences
of higher $\ell^2$-Betti numbers. We prove that all these numbers
vanish in several families selected by a ferromagnetic Ising model.
We weight a connected labelled $M$-sheeted cover by its partition
function raised to a power $q_M\ge0$ with $q_M/\log M\to\lambda<\infty$. For a tree with cycles attached at
individual vertices we solve a finite variational problem at all
positive couplings and common real fields. For every base of
cycle rank one to three we
prove that at weak coupling every maximizing or typical limit has
a treeable marked root-change relation, even at coexistence.
The threshold is uniform in the field, the coupling ratios and the
subdivision lengths. On $K_4$ an intermediate phase can close one
square everywhere without closing any triangle. On every base a
local test identifies edges whose lifts must be bridges. In particular
$\lambda\le 1/\log 2$ forces the universal covering tree at all
finite positive couplings. This threshold is sharp on each base of
cycle rank at least two. For a family with positive higher Betti numbers
we strictly increase pressure while preserving the generator supports,
counting exponents, cost and all Betti numbers.
\end{abstract}
\section{Local limits under Ising weighting}

Consider two triangles meeting at one vertex. In a connected cover
let the two circuits move fractions $1$ and $1/2$ of the sheets in
the limit. The companion paper \cite[Section 5.5]{EB} constructs two
local limits with the same radius-$100$ ball distribution, the same
counting exponent $5/4$ and the same first $\ell^2$-Betti number $1/4$.
Their second Betti numbers are $0$ and $\pi$.

A ferromagnetic Ising model on the cover excludes both limits for
every tilt considered here (Theorem~\ref{thm:A}). For these two circuits, selection
forces the counting exponent to equal the sum of the moving fractions,
here $3/2$. This obstruction applies even to the example with vanishing
higher Betti numbers. It comes from a competition on the scale
$M\log M$ for $M$ sheets. A short relation can increase the spin
partition function by closing a path. Imposing it at many roots
reduces the number of admissible permutations. The proofs below track the
loss in this count even when different phases have the same leading
free energy.

\subsection{Ensemble and observables}
Let $G$ be a finite connected simple graph of cycle rank
$r=|E(G)|-|V(G)|+1\ge1$. A labelled $M$-sheeted cover ($M\ge2$) has fibres labelled by
$[M]=\{1,\dots,M\}$ and one perfect matching per edge.
Pull back finite couplings $J_e>0$ and a common
field $H\in\R$ to a labelled cover $X\to G$. Write
\[
 Z_X=\sum_{\sigma\in\{-1,1\}^{V(X)}}
 \exp\left\{\sum_{xy\in E(X)}J_{xy}\sigma_x\sigma_y
                         +H\sum_{x\in V(X)}\sigma_x\right\}.
\]
Relabel along a fixed spanning tree so that its matchings are identities.
The remaining oriented edges give $r$ permutations of $[M]$.
Each tuple has the same number $(M!)^{|V(G)|-1}$ of preimages,
obtained by choosing the tree matchings. The uniform law gives
independent uniform permutations, conditioned on transitivity for
connected covers. With $\mathbb P_0$ denoting this
connected law, we study
\begin{equation}\label{eq:tilt}
 \frac{d\mathbb P_q}{d\mathbb P_0}(X)=
 \frac{Z_X^{q_M}}{\E_0 Z_X^{q_M}},\qquad
 q_M\ge0,\qquad q_M/\log M\longrightarrow\lambda\in[0,\infty).
\end{equation}
The letters act on sheets, with one directed edge of each colour out
of each sheet. The empirical law $\theta_X$ is obtained by rooting
this Schreier graph at a uniform sheet and taking its root component.
We use convergence of all finite rooted ball distributions, retaining
the colours and orientations. For cycles and trees we forget orientations
but distinguish edge occurrences. For example, a transposition gives
two distinct lifts of a single non-tree edge, hence a two-cycle
after tree alignment.

Write $\X_r$ for the closure of finite empirical laws and
$\X_r^\infty$ for the almost surely infinite laws in it.
The pressure $p(\theta)$ is the continuous extension of $M^{-1}\log Z_X$.
The upper and lower counting exponents $h^+,h^-$ are defined in
\eqref{eq:exponents} below. A \emph{maximizer} will mean a maximizer of
\[
       h^+(\theta)+\lambda p(\theta)-r\qquad(\theta\in\X_r^\infty).
\]
We also consider every subsequential weak limit of the distribution of
$\theta_X$ under \eqref{eq:tilt}. Statements about typical laws hold
almost surely for each such limit. This distinction matters when the
normalized log moment is only known along a subsequence.

We count all tuples locally and impose transitivity for connected
covers. By Lemma~\ref{lem:count}, $\X_r^\infty$ is precisely the space
called $\X_r$ in \cite{EB}, with the same counting exponents.

Give the sheet vertices independent uniform $[0,1]$ marks. Moving the root
along words in the letters gives a probability-measure-preserving (pmp)
equivalence relation $\Rel_\theta$. The marks distinguish distinct
vertices even in a transitive graph. Write $C$ for its cost and
$\beta_j=\beta_j^{(2)}(\Rel_\theta)$ for its $\ell^2$-Betti numbers.
These invariants refer to a measured relation. In particular, the fact
that a finite cover is a graph does not force $\beta_2$ of the limiting
relation to vanish.

\subsection{Results}

First take a tree $T$, possibly a single point. Attach $r$ simple cycles
of length at least three, each at one vertex $v_i$ of $T$, using fresh
vertices elsewhere. The $v_i$ may coincide. Allow further pendant trees
at any vertex. Take one letter around each cycle.
Write $I(o)$ for the set of letters moving the root.

\begin{mainthm}[Selection on a tree with attached cycles]\label{thm:A}
For these bases and all parameters in \eqref{eq:tilt},
\begin{equation}\label{eq:diagram}
 \lim_M\frac{\log\E_0 Z_X^{q_M}}{M\log M}
 =\max_{\theta\in\X_r^\infty}\{h^\pm(\theta)+\lambda p(\theta)-r\}
 =\max_{\varnothing\ne I\subseteq[r]}\{|I|-r+\lambda P(I)\}.
\end{equation}
Here $P(I)$ is the finite one-sheet optimization in \eqref{eq:sheet}.
Either sign gives the same maximum. For all maximizers and all typical
laws the graph becomes a tree after deleting the fixed-point loops, and
\begin{equation}\label{eq:vanish}
       h^-=h^+=C=\E |I(o)|=1+\beta_1,\qquad
                     \beta_j=0\quad(j\ge2).
\end{equation}
Almost surely $I(o)$ attains the last maximum in \eqref{eq:diagram}.
The range of $\beta_1$ among maximizers is the convex hull of the values
$|I|-1$ for optimizing sets $I$.
\end{mainthm}

The full interval at a tie concerns leading-order maximizers. Lower-order
terms may distinguish their probabilities. Mixtures of homogeneous
optimizing laws suffice to realize the interval. We assert only necessity of the local
condition on $I(o)$ in a field, since different endpoint means
can give a strict loss in \eqref{eq:diagonal}. We prove exponential exclusion
of a positive density of bounded cycles after deleting loops, and give
the analogous result without transitivity. At zero field and weak coupling
we characterize all maximizers for every cactus, allowing a cycle with
several attachment points. There the zero-field expansion makes the
local condition together with loop-deleted tree structure sufficient.

When two cycles share edges, nontrivial relations can persist even
if no generator fixes the root. The next result gives a uniform
range in which these relations admit an explicit treeing.

\begin{mainthm}[Weak coupling through cycle rank three]\label{thm:rank}
There is an absolute $t_*>0$ such that on every base of cycle rank
$1\le r\le3$ with $0<\tanh J_e\le t_*$, for all finite $H$ and
$\lambda$ in \eqref{eq:tilt}, the normalized log moment on the left
of \eqref{eq:diagram} converges to the maximum over $\X_r^\infty$
there, with either sign. Every maximizer and every typical law
has a treeable marked relation and satisfies
\[
                h^-=h^+=C=1+\beta_1,\qquad \beta_j=0\quad(j\ge2).
\]
It suffices to impose the bound on the effective couplings after
pruning leaves and summing over degree-two vertices.
\end{mainthm}

There are two mechanisms. For any number of internally disjoint paths
between two vertices, we merge matchings that coincide at a point.
The same argument works whenever simple cycles test equality of two
permutation values (Theorem~\ref{thm:theta}). On the tetrahedron
$K_4$ no choice of spanning tree achieves this. We keep four triangles
and one square, then contract the connected pieces of their closed
lifts. At zero field, unequal couplings can select a phase in which
the square closes everywhere and each triangle has return probability
zero (Figure~\ref{fig:square}). For equal couplings the intermediate
phase disappears.

\begin{mainthm}[A test for individual edges]\label{thm:bridges}
For any base and parameters in \eqref{eq:tilt}, define $b_e$ by
\eqref{eq:be} using only the fields and couplings at the two ends
of $e$. At every maximizer and every typical law, all lifts of edges
with $\lambda b_e<1$ are almost surely bridges. If deleting these
base edges leaves each component of cycle rank at most one, the
conclusions of Theorem~\ref{thm:rank} hold. In particular, for
$\lambda\le1/\log 2$ the universal covering tree is the unique
maximizing and typical law. This universal threshold is sharp
on each fixed base of cycle rank at least two.
\end{mainthm}

Here bridges refer to the local limit on the vertices of the cover
before aligning the spanning tree. The test applies even if the
normalized log moment is not known to converge. The higher Betti
numbers split as a sum over the remaining components.

For the next result the base is arbitrary. Remove $k$ non-tree edges,
$1\le k<r$, keeping the tree. Denote the resulting graph by $G_0$. For
$\nu\in\X_{r-k}$, let $\Ext_k\nu$ be the limit after adding $k$
independent uniform permutations to finite models of $\nu$.
Let $R_\nu(w)$ be the probability that the word $w$ fixes the root.

\begin{mainthm}[Exclusion by a quotient]\label{thm:B}
Suppose there are finite covers
$A_l\stackrel{\pi_l}{\longrightarrow} B_l\to G_0$ with constant
fibre size for each map. Their degrees over $G_0$ tend to infinity
and their local laws tend respectively to $\nu,\eta$. Assume
\begin{equation}\label{eq:hyp}
       R_\eta(w)>R_\nu(w)\ \text{for some word }w,\qquad
       h^-(\eta)\ge h^+(\nu).
\end{equation}
Then $\Ext_k\nu$ is excluded for every choice of the parameters in
\eqref{eq:tilt}. It fails to maximize, and some fixed neighbourhood has
probability at most $\exp(-cM\log M)$ for all large $M$, with $c>0$.
This holds also for the ensemble of all covers, using $\X_r$.
\end{mainthm}

The quotient maps are required only before adding the permutations.
Independent new edges over two points in a common fibre need not project
to the same edge. We handle this obstruction by a dichotomy. If a
magnetization at a cut edge fluctuates, a rewiring increases pressure
while keeping the number of models at leading order. In the constant case
we impose the limiting endpoint magnetizations as constraints on the old
cover. A strict comparison survives these constraints.

\begin{mainthm}[Pressure improvement at fixed invariants]\label{thm:C}
Let $r=2+k$, $k\ge1$. On $\Lambda=(F_b)^j$, $b,j\ge2$, number the
standard generators $g_1,\ldots,g_{jb}$ in any order and put $g_0=1$,
$d=jb+1$. On $\Lambda\times\Z/d\Z$ use the two permutations
\begin{equation}\label{eq:layer}
  X(x,i)=(x,i+1),\qquad Y(x,i)=(g_i x,i).
\end{equation}
Root at $(1,i)$ with uniform $i$. Let $\nu$ be any finite or countable
mixture of these laws. On any base of the indicated rank, assign the
two letters to two non-tree edges and use $\theta=\Ext_k\nu$.
Then Theorem~\ref{thm:B} applies. Moreover there is a law
$\xi\in\X_r^\infty$ with $p(\xi)>p(\theta)$, the same probability of
moving the root for each generator, and the same $h^-,h^+,C$ and
$\beta_j$ for every $j\ge0$.
\end{mainthm}

For $b=j=2$ and $k=1$ the two laws have $h^\pm=C=2$,
$\beta_1=1$ and $\beta_2=1/5$. Thus the complete list of these
invariants still permits strict pressure comparisons.
Section~\ref{sec:examples} allows additional types in the mixture.

We conjecture that on every base all higher Betti numbers vanish
for every maximizing law and every typical law in the connected
ensemble (Conjecture~\ref{conj:vanish}). Theorem~\ref{thm:C} concerns
a particular class of candidates with positive higher Betti numbers.
Its competitor depends on the couplings and field and is not asserted
to maximize.

\subsection{Relation to earlier work}

The zero-field weak-coupling diagrams for cycle rank two and for
cacti are due to \cite[Theorems 3.7 and 3.10]{W2}. We use the
short-cycle count of \cite[Lemma 2.7]{W1} and the distinction between
double and triple matches in \cite{W2}. We retain a strict loss for
the remaining cycles. Theorem~\ref{thm:A} allows arbitrary positive
couplings and real fields on the indicated subclass of cacti.
Theorem~\ref{thm:rank} uses a pressure comparison that remains uniform
after some cycles are forced to close. The edgewise bound of
Theorem~\ref{thm:bridges} refines the estimate $2J_{\max}$ per cut
used for the tree phase in \cite[Lemma 2.8]{W1}. With one weak
non-bridge edge at zero field, \cite[Corollary 6.13]{W7} locates
the last transition for all covers. Here we determine when a given
edge must lift to bridges in the connected limit and obtain a sharp
uniform threshold for the free tree (Corollary~\ref{cor:sharp}).

For $K_4$, \cite[Theorems A and C]{W4} gives the zero-field diagram
at a small uniform coupling and resolves the connected transition
window. We use its decomposition of the triangle union
\cite[Lemmas 2.2 and 2.3]{W4}. Our extension to unequal couplings
requires a choice among competing squares. We determine the leading
zero-field diagram and prove treeability also in a field. We do not
compute the subleading weights of coexisting phases. In a different
ensemble, fixed-degree regular graphs conditioned to have linearly
many triangles concentrate most triangles in clique components
\cite[Theorem 2]{HLM}. In a connected nontrivial cover of $K_4$ such
components are forbidden.

Vontobel \cite[Theorem 33]{V} related the Bethe partition function to
an average over graph covers. Ruozzi \cite[Theorems 3.8 and 4.1]{R}
proved a cover inequality for log-supermodular models.
Csikv\'ari \cite[Theorem 1.12]{Cs} gives a comparison for two-lifts
with a symmetric nonnegative $\mathrm{TP}_2$ interaction.
We use the averaging principle on selected edges and prove a
quantitative cover inequality for a family of short cycles.
Dembo, Montanari and Sun
\cite[Theorem 1.9]{DMS} compute the pressure for a common ferromagnetic
coupling on uniformly sparse, locally tree-like graphs. We allow
edge-dependent couplings and optimize over local limits in which
the blocks joined by new edges may themselves contain cycles.

The permutation count is related to the sofic dimension of measured
relations \cite{DKP,W3}. Gaboriau's results on cost and $\ell^2$-homology
\cite{G1,G2} identify the invariants once a treeing is known.
Gaboriau and Seward \cite[Theorem 9.4]{GS} study sofic entropy of
algebraic actions with a specified approximation. The count here ranges
over the approximating permutations themselves.
The companion \cite{EB} concerns realization and uses the layered
actions \eqref{eq:layer}. We include the arguments about these actions
needed for selection. No result below depends on the availability of
that manuscript.

\section{Counting, local pressure and replication}\label{sec:local}

\subsection{Local counts}
Let $N_M(U)$ count ordered $r$-tuples of permutations of $[M]$ whose
empirical law belongs to the open set $U$. We use natural logarithms,
$s_M=\log M!$, $\log 0=-\infty$ and
\begin{equation}\label{eq:exponents}
 h^+(\theta)=\inf_{U\ni\theta}\limsup_M \frac{\log N_M(U)}{s_M},
 \qquad
 h^-(\theta)=\inf_{U\ni\theta}\liminf_M \frac{\log N_M(U)}{s_M}.
\end{equation}
An empirical law is invariant under moving the root along any fixed
word. This property passes to the limit. The degree bound makes
$\X_r$ compact and metrizable. The set $\X_r^\infty$ is closed since
a component with at most $l$ points is detected at finite radius.
Both exponents are upper semicontinuous by their neighbourhood definitions.

\begin{lemma}\label{lem:count}
Let $c(\theta)=\E_\theta(1/|\mathrm{Orb}(o)|)$, with $1/\infty=0$. Then
\[
        1-c(\theta)\le h^-(\theta)\le h^+(\theta)\le C(\theta).
\]
On $\X_r^\infty$ both counts can be restricted to transitive tuples
without changing the exponents. Every limit of transitive tuples of
increasing size belongs to this set.
\end{lemma}

\begin{proof}
Here are direct counting arguments, including the nonergodic case.
The function $c$ is continuous by truncation. For a model on $m$
points with $b$ components take $n$ copies. The number of simultaneous
conjugates is at least
$(mn)!/((nb)!\,m^{nb})$, since one specifies a permutation of the
components and a single image in each target component. For intermediate sizes leave fewer
than $m$ extra points fixed by all letters. First let $n$ grow and then
let the models approach $\theta$. Since $b/m\to c(\theta)$, the lower
bound follows.

Near an infinite law there are at most $\eps M$ components in a
sufficiently small neighbourhood. Choose one point per component and
cyclically permute their images under the first letter. A permutation
edge lies on a cycle, so this joins the components. At most $O_R(\eps M)$
balls of fixed radius $R$ change and the multiplicity is at most
$2^M M^{\eps M}$. Start in a smaller neighbourhood and let $\eps$
decrease to zero. The last assertion follows from the finite component
test.

For the upper bound recall that a graphing is a countable family of
measure-preserving partial bijections generating the relation modulo
null sets. Its cost is the sum of the domain measures, and $C$ is the
infimum of these sums. We give the coding argument behind the cost
bound in \cite[Proposition 5.9]{W3}, related to the ergodic result
of \cite[Proposition 4.5]{DKP}.
Choose a graphing within $\eps$ of $C$ and split each map into
restrictions of words by taking the first word with the prescribed
endpoint. Finitely many pieces and a finite path length suffice to
express the generator steps except for a total error in measure below
$\eps$, summed over the generators. Approximate the selected domains
in measure by finite ball tests using finite dyadic vertex colours
from the marks. Availability of a path depends on membership in only
finitely many translates of these domains, including the preimages
needed for inverse steps. By invariance we can keep total domain
measure below $C+2\eps$ and total failure measure below $2\eps$.

Colour a nearby finite tuple independently. The expected sum of the
domain sizes and number of failed steps is at most $(C+5\eps)M$,
by locality. Equality of endpoints is tested as equality of vertices
in the ball, as it is with diffuse marks. Fix a colouring achieving
this bound. Record the domains, the failed positions and, for each
successful step, one of finitely many path instructions. These choices
cost $\exp(O_\eps(M))$. The images on the domains and on failed steps
cost at most $M^{(C+5\eps)M}$, and determine the tuple. Inverse steps are recovered from forward
images since every word is a permutation and is injective on any
restricted domain. This proves
the upper bound.
\end{proof}

A graphing whose class graphs are trees is a treeing. It realizes
cost \cite[Theorem IV.1]{G1}. Its one-dimensional contractible complex
gives
\begin{equation}\label{eq:treebetti}
 \beta_0=c,\qquad \beta_1=C-1+c,\qquad \beta_j=0\quad(j\ge2)
\end{equation}
by \cite[Theorem 3.13 and Corollary 3.23]{G2}. In particular, if the
only cycles are fixed-point loops, the moving parts of the letters give
a treeing. In this case
\begin{equation}\label{eq:treecount}
             h^-=h^+=C=\E |I(o)|.
\end{equation}
For the missing lower bound take a good finite model of size $m$,
make $n$ copies, keep loops fixed and independently match the copies
along each moving arrow. If there are $a$ such arrows there are
$(n!)^a$ choices. Balls whose projections are trees after deleting
loops are preserved for every choice, by transporting the copy labels
along the tree. Their fraction tends to one at each fixed radius as
$m$ increases. Fill a remainder of size less than $m$ and pass first
to large $n$, obtaining $a/m$ in the exponent. This argument uses no
ergodic decomposition formula for $h^\pm$.

\subsection{Local continuity}
We give the pressure and magnetization estimates used below. They
apply also to edges deleted from the graph. By spin reversal we may
start with $H\ge0$.

\begin{lemma}\label{lem:local}
On finite graphs of bounded degree with bounded nonnegative couplings
and bounded nonnegative fields, the log partition function per vertex
is uniformly approximable by averages of bounded functions of finite
weighted balls. If all fields are at least $d>0$, individual magnetizations
are uniformly approximable from such balls and covariances of spins
tend uniformly to zero as distance tends to infinity.
\end{lemma}

\begin{proof}
Divide by the all-plus weight and use variables $z_v$ for the down-spin
activities. The polynomial obtained is
$\sum_S\prod_{v\in S}z_v\prod_{e\in\partial S} e^{-2J_e}$.
For completeness the Lee--Yang disk property here follows by contraction.
An edge factor $1+t(x+y)+xy$, $t=e^{-2J_e}$, has no zero in the open
bidisk since $|1+tx|^2-|t+x|^2=(1-t^2)(1-|x|^2)$, with $t=1$
handled by factorization. Start with separate incidence variables.
At each vertex replace $A+Bx+Cy+Dxy$ by $A+Dz$. With the other
variables in the disk, if $D\ne0$, setting $x=y$ gives $|D|\le|A|$ by
the product of the two roots. For $D=0$ the bound is immediate. This proves nonvanishing throughout the contraction.
Isolated vertices give $1+z_v$.

Set $z_v=e^{-2h_v}z$. On a graph of $N$ vertices the coefficient of
degree $l\ge1$ in the logarithm at zero is bounded by $N/l$ by summing
inverse powers of zeros. Each multivariate monomial in the logarithm
has connected support, by factorization after the other variables are
set to zero. Split its contribution equally over its support. Terms
through degree $l$ use balls of radius $l+1$, including edges leaving
the support. Each fixed-degree local sum is bounded by the degree
and weight bounds. At $z=e^{-2a}$ for any $a>0$ the tail is uniformly
summable after division by $N$. Removing the additional field costs
at most $a$ per vertex. The all-plus term is already local.

With a positive lower bound on the fields, the logarithmic derivative
$m_v=1-2z_v\partial_{z_v}\log P$ of the normalized polynomial $P$
has modulus at most $1+2b/(1-b)$ on $|z_i|\le b<1$, by affinity in
$z_v$ and the disk property. Cauchy's estimate on a slightly larger
polydisk bounds $-2z_w\partial_{z_w}m_v=\Cov(\sigma_v,\sigma_w)$
there as well. Expand along the common radial variable, with radius
strictly greater than one at the physical activities. The tails are
uniform and the mixed terms must connect $v$ to $w$. This proves both
assertions.
\end{proof}

Replacing each sheet by the fixed spanning tree transfers the first
assertion to the topology of sheet laws. Thus $p$ is continuous and
affine. For any closed $K\subseteq\X_r$,
\begin{equation}\label{eq:compact}
 \limsup_M\frac{\log\E_0[\one_{\{\theta_X\in K\}} Z_X^{q_M}]}{M\log M}
 \le\sup_{\theta\in K\cap\X_r^\infty}
                 \{h^+(\theta)+\lambda p(\theta)-r\}.
\end{equation}
For open sets the reverse inequality holds with both lower limits
and $h^-$. Indeed $|\log Z_X|=O(M)$, transitivity has probability at
least $1/M$ by forcing one cycle, and $s_M\sim M\log M$.
For the upper bound cover $K$ by finitely many neighbourhoods controlling
the count and pressure. Outside $\X_r^\infty$ sufficiently small
neighbourhoods eventually contain no transitive models. For the lower
bound restrict to a neighbourhood of one law and use Lemma~\ref{lem:count}.
For all covers replace $\X_r^\infty$ by $\X_r$. Whenever the two global
suprema agree we have a limit and exponential exclusion on any closed
set disjoint from the maximizing set. Typical laws then maximize.
We make no assertion of equality of the exponents for general laws.

\subsection{Averaging only selected edges}
The following form of the cover calculation will be used twice. It
permits an entire old cover to be treated as one block. Split a finite
model into disjoint blocks with positive internal weights $w_B(x)$ on
their spin configurations. The remaining edges $ij$ have factors
$D_{ij}(x_i,x_j)>0$, and can even join two sites of one block. Define
\begin{align}
 F_D(a,b)&=\max_{Q:\,\E_Q s=a,\,\E_Q t=b}
          \{\E_Q\log D(s,t)-\mathrm I_Q(s;t)\},\label{eq:edge}\\
 \cB(X)&=\max_{(\mu_B)}
 \left\{\sum_B[\mathsf H(\mu_B)+\E_{\mu_B}\log w_B]
                +\sum_{ij} F_{D_{ij}}(m_i,m_j)\right\}.\label{eq:block}
\end{align}
Here $\mathsf H$ is Shannon entropy, $\mathrm I$ is mutual information,
$\mu_B$ is a probability law on a block and $m_i$ is its spin mean
at $i$. These edge functions are continuous up to the boundary since a
two-spin table with prescribed marginals ranges over an interval with
continuous endpoints.

Make $n$ copies of the system. Keep each block intact and independently
match the copies across each remaining edge. Then
\begin{equation}\label{eq:replicate}
       \lim_{n\to\infty} n^{-1}\log\E Z_{\widehat X}=\cB(X).
\end{equation}
Indeed specifying the empirical block distributions gives log multiplicity
$n\sum_B\mathsf H(\mu_B)+O_X(\log n)$. Given the lists of spins, the
log probability of a two-spin table is $-n\mathrm I_Q+O(\log n)$ by
the factorial formula for matching two lists. This holds also for
endpoints in the same block. The number of types is polynomial for
fixed $X$. Round the block frequencies first and then round the upper
left entry of each edge table in its allowed integer interval. This
proves both bounds, as in the combinatorial interpretation of the
Bethe partition function \cite{V}.

Consider bounded-degree Ising systems with uniformly bounded nonnegative
couplings and uniformly bounded nonnegative fields. If almost every ball
of each fixed radius contains no simple cycle using a rematched edge,
then
\begin{equation}\label{eq:bridgeapprox}
                      \log Z_X=\cB(X)+o(|V(X)|).
\end{equation}
In such a ball contract each connected piece of unaltered edges
\emph{within the ball}. The resulting tree allows consistent numbering
of the copies. Thus for every rematching the ball lifts unchanged.
Lemma~\ref{lem:local} compares the log partition functions per vertex
uniformly in $n$ and the rematching. Taking the expectation before the
log preserves the bounds. The error is uniform over bounded nonnegative
site fields copied along with the vertices. Positive scalar factors
per vertex or edge that are copied unchanged cancel in this comparison.
There is no requirement of a type-count estimate uniform in the size
of the old blocks.

\section{A tree with attached cycles}\label{sec:tree}

\subsection{A finite optimization}
Use the geometry of Theorem~\ref{thm:A} and reverse the spins if
necessary to make $H\ge0$. Summing the pendant trees leaves
nonnegative fields since
$\cosh(h+J)\ge\cosh(h-J)$ for $h,J\ge0$. View cycle $i$ as a path
from its attachment point back to that point. The kernel obtained
after summing its interior spins has the form
\[
           c_i^{\rm path}\exp(K_i st+u_i s+u'_i t),\qquad K_i>0,\quad u_i,u'_i\ge0.
\]
The transfer matrices and positive diagonal field matrices have positive
determinants. Thus the cross ratio is greater than one. With no interior
fields the linear terms vanish by symmetry. Increasing an interior
field increases the log odds at one endpoint with the other endpoint
fixed, since the endpoint and interior spin have nonnegative covariance
by the same determinant argument on the intervening path. Averaging
over the two choices of the fixed endpoint proves the signs.

Each sheet receives both fields $u_i,u'_i$ once, even at a fixed point.
Include these shifts and the constants $c_i^{\rm path} e^{K_i}$ in the one-sheet
weight $w(x)$ on $\cS=\{-1,1\}^{V(T)}$, retaining all earlier scalar
factors. For permutations $\pi_i$ this gives
\begin{equation}\label{eq:reduced}
 Z_X=\sum_{(x^a)}\prod_a w(x^a)
             \prod_{i,a}D_i(x^a_{v_i},x^{\pi_i a}_{v_i}),\qquad
                         D_i(s,t)=e^{K_i(st-1)}.
\end{equation}
Write $X$ also for the sheet multigraph in this representation. A
loop contributes one. Use the same weights on any subgraph, including
the full vertex weight on each retained vertex.

Let $g_i(m)=F_{D_i}(m,m)$ in \eqref{eq:edge}. We have
\begin{equation}\label{eq:diagonal}
              2 F_{D_i}(m,n)\le g_i(m)+g_i(n).
\end{equation}
Indeed the optimal interior table is proportional to $D_i$ times
one-site factors. In the mixed derivative the two marginal entropies
drop out. By Legendre duality this derivative equals minus the
off-diagonal entry of the inverse covariance matrix, which is positive
by the cross ratio. Compare \cite[Theorems 7--8]{WJ} with the opposite
free energy convention. Integrate over the square with endpoints $m,n$,
use symmetry and take limits at the boundary.

For $z\in[0,1]^r$ put
\begin{equation}\label{eq:sheet}
 P(z)=\max_{\mu\in\mathcal P(\cS)}
 \left\{\mathsf H(\mu)+\E_\mu\log w+
     \sum_i z_i g_i(\E_\mu x_{v_i})\right\},\qquad P(I)=P(\one_I).
\end{equation}
It is convex in $z$. On a subgraph $Y$ of girth greater than $R$, let
$z_{ai}$ be half the degree in colour $i$ at $a$. By
\eqref{eq:block}--\eqref{eq:bridgeapprox} with one block per sheet,
\begin{equation}\label{eq:core}
 \log Z_Y\le\sum_{a\in V(Y)}P(z_a)+|V(Y)|\eps_R,\qquad\eps_R\to0 .
\end{equation}
The estimate is uniform because every fixed ball is eventually a tree
of blocks. Each edge contributes at most the half-sum in
\eqref{eq:diagonal}. When $z_a=\one_I$ everywhere, equality in the
block maximization follows by using a common optimizing distribution.
Hence on any locally tree-like sequence with these degrees, the
pressure tends to $P(I)$.

\subsection{The vertices outside the core}

Fix $R\ge3$ and choose a smallest set $F$ of edges meeting every simple
cycle of length at most $R$, including loops and pairs of parallel
edges. Write $f=|F|$ and let $b$ count its non-loops. Each edge in
$F$ has a witness cycle containing no other member of $F$. Thus for
connected $X$, $Y=X-F$ stays connected. Peel leaves from $Y$ until its
minimum degree is at least two, retaining a singleton if $Y$ is a tree.
Denote the resulting subgraph by $C_0$ and put $n=M-|V(C_0)|$. Then
\begin{equation}\label{eq:balance}
         f=rM-|E(C_0)|-n.
\end{equation}
In a field, removing leaves can produce different fields at their
parents. We instead sum paths in the original graph, with both ends
fixed.

\begin{lemma}\label{lem:paths}
There is a constant $\delta>0$ independent of $R$ and $M$ such that
\[
        \log Z_X\le\log Z_{C_0}
                  +n\max_i P(\{i\})-\delta b.
\]
\end{lemma}

\begin{proof}
Represent $D_i(s,t)$ as the inner product of two unit vectors
$d_i(s),d_i(t)$ in $\R^2$. The two vectors for either colour are
linearly independent with positive inner product. Let $B_i$ have
columns $\sqrt{w(x)}\,d_i(x_{v_i})$ indexed by $x\in\cS$.
For the Euclidean operator norm put
\[
       \rho_i=\|B_i\|^2,\quad \rho_*=\max_i\rho_i,\qquad
       \gamma=\max_{i,s}\|B_i^{\mathsf T}d_i(s)\|/\sqrt{\rho_i}<1 .
\]
Indeed $B_i B_i^{\mathsf T}d_i(s)$ has a positive coefficient along
$d_i(-s)$ in this basis. Thus $d_i(s)$ cannot be a top eigenvector.
The partition function of a one-colour cycle of length $l$ is
$\operatorname{tr}((B_iB_i^{\mathsf T})^l)$. Letting $l\to\infty$
and using the observation after \eqref{eq:core} gives
$\log\rho_i=P(\{i\})$.

Consider a path with $l\ge1$ distinct new internal vertices, colours
$i_0,\ldots,i_l$ and fixed endpoint spins $s,t$ at the two relevant
sites. The endpoints can belong to the same sheet. Summing its interior
weights gives, in increasing order of $j$ from left to right,
\begin{align*}
 &d_{i_0}(s)^{\mathsf T}
 \left(\prod_{j=1}^l B_{i_{j-1}}B_{i_j}^{\mathsf T}\right)d_{i_l}(t)\\
 &\quad=(B_{i_0}^{\mathsf T}d_{i_0}(s))^{\mathsf T}
 \left(\prod_{j=1}^{l-1}B_{i_j}^{\mathsf T}B_{i_j}\right)
 (B_{i_l}^{\mathsf T}d_{i_l}(t))\\
 &\quad\le\gamma^2\sqrt{\rho_{i_0}\rho_{i_l}}\prod_{j=1}^{l-1}\rho_{i_j}
 \le\gamma^2\rho_*^l .
\end{align*}
The common column index sums the entire sheet even when the path
changes attachment point there.

Start with the vertices of $C_0$ reached. In the original $X$ with
loops deleted every vertex has even degree. Any connected component
of the unreached induced graph therefore has a positive even number
of boundary edges. Take two and join their inner ends by a simple
path in that component, allowing the inner ends to coincide. Mark the
internal vertices of the resulting path reached and repeat. If there
are $N_p$ paths they use $n+N_p$ edges outside the core
(see Figure~\ref{fig:paths}). By
\eqref{eq:balance} exactly $b-N_p$ non-loops remain unused.

For each unused edge $e$ in the current graph $X'$ we have
$\log Z_{X'}\le\log Z_{X'-e}-c_1$ with a uniform $c_1>0$. In the model with that edge absent,
conditional on all other sheets every configuration on one endpoint
sheet has probability at least
$\min w\,(\min D_i)^{2r}/(|\cS|\max w)$, with the minimum taken over
all colours and spins. Thus disagreement has uniformly positive
probability, and on disagreement $D_i<1$. Remove the unused edges and
sum the paths in reverse order. Each interior is then free of all
other edges. Taking $\delta=\min(c_1,-2\log\gamma)$ proves the lemma.
\end{proof}

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=0.94cm,y=0.81cm,thick]
\foreach \a/\x/\y in {1/0/0,2/1/1,3/2/0,4/1/-1,5/3.15/1,6/4.3/0,7/5.95/1,8/5.95/-1}
  \coordinate (p\a) at (\x,\y);
\draw[ink] (p1)--(p2)--(p3)--(p4)--cycle;
\draw[lagoon,line width=1.45pt] (p3)--(p5)--(p6)--cycle;
\draw[rust,line width=1.45pt] (p6)--(p7)--(p8)--cycle;
\draw[ink,densely dashed] (p7) to[bend left=33] (p8) (p7) to[bend right=33] (p8);
\foreach \a in {1,2,3,4,5,6,7,8} \fill[ink] (p\a) circle (2.35pt);
\node[ink,below] at (1,-1.08) {\small core};
\node[lagoon,above] at (3.15,1.1) {\small first path};
\node[rust,below] at (5.37,-1.08) {\small last path};
\node[anchor=west,align=left,text width=6.15cm,font=\small] at (6.8,0)
{Remove the two dashed edges. Sum the last path with its endpoint fixed,
 then sum the first path. Each summation gives a strict bound.};
\end{tikzpicture}
\caption{The path construction in Lemma~\ref{lem:paths} for $R=3$.
Both paths return to their starting vertex. Loops and colours are omitted.}
\label{fig:paths}
\end{figure}

\subsection{Counting the cuts and completing the proof}

Write $\Phi$ for the last maximum in \eqref{eq:diagram}. At a core
vertex other than the singleton exception, $\sum_i z_i\ge1$.
The convex function $\sum_i z_i-r+\lambda P(z)$ is at most $\Phi$
there. Indeed the extreme points of this truncated cube are the
nonzero binary vectors. Two fractional entries can be varied at fixed
sum and one fractional entry leaves the sum constraint slack.
Each peeled vertex contributes at most
$1-r+\lambda\log\rho_*\le\Phi$. By \eqref{eq:core},
\eqref{eq:balance} and Lemma~\ref{lem:paths},
\begin{equation}\label{eq:loss}
        \lambda\log Z_X-f
     \le M\Phi+\lambda M\eps_R+O(1)-\lambda\delta b .
\end{equation}
For all covers simply use $Y$ instead of peeling, bound each deleted
non-loop by the same strict loss $c_1$, and allow $I=\varnothing$
in the maximum over the whole cube.

Under independent uniform permutations,
\begin{equation}\label{eq:cutcount}
                 \PP_{\all}(f=l)\le e^{O_{R,r}(M)}M^{-l}.
\end{equation}
Fix candidate hidden sources in each colour and reveal every other
image. If $l_i$ arrows are hidden in colour $i$, there are
$\prod_i l_i!$ equiprobable completions. The witness cycle requires
each image to lie in a revealed ball of radius $R$ around its source.
Thus at most a constant to the power $l$ are possible. Sum over at
most $2^{rM}$ choices and use $\sum_i\log l_i!\ge l\log M-O_r(M)$.
This union bound permits a data-dependent choice of $F$.

Let $s_L$ be the probability that the root lies on a simple cycle
of length $2$ through $L$. For $R\ge L$,
\[
             M s_L(\theta_X)\le B_L b,\qquad B_L=2\sum_{j=0}^L(2r)^j .
\]
Combine \eqref{eq:loss} and \eqref{eq:cutcount} for each $l$, then let
$M\to\infty$ before $R\to\infty$. For $\lambda=0$ use $f\ge b$ directly.
For any set $U$ of empirical laws the result is
\begin{equation}\label{eq:strict}
 \limsup_M\frac{\log\E_0[\one_{\{\theta_X\in U\}}\,Z_X^{q_M}]}{M\log M}
 \le\Phi-\frac{c_\lambda}{B_L}\inf_U s_L,\qquad
 c_\lambda=\begin{cases}\lambda\delta&\lambda>0,\\1&\lambda=0.\end{cases}
\end{equation}
Shrinking neighbourhoods of an infinite law gives the same bound on
$h^++\lambda p-r$, by continuity and Lemma~\ref{lem:count}.

Conversely, for a nonempty $I$ set the colours outside $I$ to the
identity, make one in $I$ a uniform $M$-cycle and take the rest in $I$
independently uniform. The probability of the restrictions before
conditioning is $(M!)^{|I|-r}/M$. A fixed exploration collides with
probability $O(1/M)$, since a partial exposure of the single cycle
only forbids closing a proper cycle. The limit $\tau_I$ is the free
tree in the moving colours, with pressure $P(I)$ by \eqref{eq:core}
and the equality following it. The empty set in the unrestricted
ensemble is immediate. This proves \eqref{eq:diagram}.

Now \eqref{eq:strict} gives exponential exclusion whenever $s_L$
is bounded away from zero. At every maximizer and at typical laws
all the $s_L$ vanish. Moving the root along countably many words shows
that almost surely there is no such cycle anywhere. Equations
\eqref{eq:treebetti} and \eqref{eq:treecount} apply. For any such
law and fixed $R$ there are only $o(M)$ edges on non-loop cycles of
length at most $R$ along an approximating sequence. Delete them at
cost $o(M)$, use \eqref{eq:core}, then let $R\to\infty$. This gives
$p(\theta)\le\E P(I(o))$. In the connected limit $I(o)$ is nonempty,
so equality in the global bound requires it to be optimizing almost
surely. Mixtures of the optimizing $\tau_I$ are approximable by
disjoint unions followed by joining. Their pressure and exponent
are affine by locality and \eqref{eq:treecount}. This proves the
interval assertion and completes Theorem~\ref{thm:A}.
With a unique optimizing set the same root-change argument forces
the entire law to be $\tau_I$.

\subsection{All cacti at zero field}

For a cactus, each edge lies on at most one simple cycle. Take
one non-tree edge per cycle $C_i$. In zero field write
$A_i=\log(1+\prod_{e\in C_i}\tanh J_e)$ in decreasing order and
$p_B=|V(G)|\log 2+\sum_e\log\cosh J_e$.

\begin{proposition}\label{prop:cactus}
For $0<\tanh J_e\le t_0(G)$ sufficiently small and every
$\lambda\in[0,\infty)$, the connected
maximizers are precisely the laws in $\X_r^\infty$ which have a tree
after loop deletion and satisfy
\[
 I(o)\in\arg\max_{\varnothing\ne I\subseteq[r]}
                 \sum_{i\notin I}(\lambda A_i-1)\quad\text{almost surely}.
\]
The exponential exclusion in \eqref{eq:strict}, with a possibly different
constant, holds in both ensembles. The optimal value $\Phi$ there is
$\lambda p_B+\max_I\sum_{i\notin I}(\lambda A_i-1)$, with
$I\ne\varnothing$ required only for connected covers.
\end{proposition}

\begin{proof}
We recall the estimates behind \cite[Section 3.4]{W2} to track the
strict loss. Let $f_i$ be the number of fixed points, $d_i=M-f_i$,
and $U=\log Z_X-Mp_B$. Now $f=\sum_i f_i+b$. For a threshold $\omega>0$,
$\eta=1/16$ and some $\zeta<1$,
\begin{equation}\label{eq:residual}
 0\le U-\sum_i A_i f_i
 \le \eta\sum_{A_i>\omega} A_i d_i+\eta\omega b+K_0 M\zeta^R .
\end{equation}
Indeed the even-subgraph expansion gives the lower bound from the
edge-disjoint closed lifts. Decomposing each even subgraph into
simple cycles bounds the remainder by the sum of products of
$\tanh J_e$ on other simple cycles. Each such cycle contains a moved
lift of some $C_i$ as a proper subpath, by taking a shortest closed
segment of its projection. Its weight is at most
$2A_i t_0^{l-|C_i|}$ for length $l>|C_i|$.
The cycle projects on the sheets to a nonempty closed trail of moving
edges, each used at most once. If $l\le R$ it therefore meets one of
the $b$ cut edges. Charge to the moved edge of type $i$ when $A_i>\omega$
and otherwise to a cut edge. At most $\deg_{\max}(G)^l$ cycles of
length $l$ use a specified edge. Since $l-|C_i|\ge\max(1,l-|E(G)|)$,
the geometric sum after factoring out $A_i$ or $\omega$ is uniformly
small for small $t_0$, independently of $\omega$ and all coupling
ratios. This gives \eqref{eq:residual}, with the tail for $l>R$.

For $\lambda=0$ use $f\ge b$ as in \eqref{eq:strict}.
Take $\omega=2/\lambda$ for $\lambda>0$. In $\lambda U-f$ the term
$\eta\lambda A_i d_i$ is absorbed by $(\lambda A_i-1)d_i$ whenever
it occurs. The bound is $M\sum_i(\lambda A_i-1)_+-(1-2\eta)b$
plus the tail. The first term is attained to leading order by identity
constraints, also on the connected side for $\lambda\le1/A_r$.
For connected $X$ and $M>1$ put $\sigma_*=\sum_i d_i-M\ge0$.
A spanning tree on the sheets uses $M-1$ moving edges, leaving
$\sigma_*+1$ others. These meet every non-loop cycle. The charging
argument only needs a set meeting those cycles, so we may use
$\sigma_*+1$ in place of $b$ in \eqref{eq:residual} with $R=\infty$
and $\omega=2A_r$.
Since $M\sum_{i<r} A_i-\sum_i A_i f_i=A_r\sigma_*+\sum_i(A_i-A_r)d_i$,
we have $U\le M\sum_{i<r}A_i+2\eta A_r$. Use this for the increment
above $1/A_r$, keeping the strict loss at $1/A_r$. An $M$-cycle of
colour $r$ and identities elsewhere achieve the lower bound.
The argument for \eqref{eq:strict} now applies. For laws with no
non-loop cycles, use $\omega=A_1$ and $b=o(M)$ at fixed $R$ before
sending $R$ to infinity. This gives
$p=p_B+\E\sum_{i\notin I(o)}A_i$. Equation \eqref{eq:treecount}
proves both directions.
\end{proof}

\section{Weak coupling and returns along simple cycles}\label{sec:theta}

For this section and the next, prune pendant trees and suppress
degree-two vertices as in Section~\ref{sec:tree}. Keep a single loop
for a cyclic core. Call the resulting multigraph $G'$ and retain
the effective fields $h_v$ and couplings $K_e$. An edge is an
oriented matching, with distinct incoming and outgoing incidences
even for a loop. Each arrow is one edge occurrence. In particular
a loop and a pair of distinct parallel edges are simple cycles of
length one and two, respectively. A simple cycle is counted without
a starting point or orientation.

The suppression changes pressure by a common additive constant.
The product along a path gives its matching. Extending a tree across
the paths shows that the $r$ remaining letters can be kept unchanged.
Changing the tree induces mutually inverse word maps on tuples and
on local laws, preserving counts and the marked relation. For two
successive edges with hyperbolic tangents $a,b$ and intermediate
field of hyperbolic tangent $z$, the cross ratio after summation is
\[
 \frac{(1+ab)^2-(a+b)^2z^2}{(1-ab)^2-(a-b)^2z^2}.
\]
It is nonincreasing in $z^2$. Thus $t_e=\tanh K_e$ is at most the
product of the original hyperbolic tangents on the path. For $r\ge2$,
$G'$ has at most $2r-2$ vertices and $3r-3$ edges by the degree sum.

\subsection{A comparison after some returns have been fixed}

Set $\rho=\max_e t_e$, $m_v=\tanh h_v$, $a_v=1-m_v^2$ and
\[
             u_e=t_e\sqrt{a_xa_y}\quad(e=xy),\qquad
             w_C=\prod_{e\in C}u_e .
\]
Here $u_e$ is indexed by the edge occurrence even for parallel edges.
Let $R_C$ be the probability of returning after following $C$ once
from a uniform point over a specified vertex of $C$. The choice of
vertex does not matter. Write $\epsilon_l$ for the sum over base
vertices of the total variation distances between two radius-$l$
ball laws in the expanded cover of $G'$, recording all incidences.
The leading coefficient for a simple cycle in a common field
was computed in \cite[Lemma 6.1]{W8}. We need a remainder estimate
relative to the heaviest cycle whose return has yet to be fixed,
even when the effective fields differ and its weight is arbitrarily
small compared with those of the fixed cycles.

\begin{lemma}\label{lem:cycles}
Suppose $\epsilon_l\le B^l D$ for all $l\ge1$, $B\ge1$, and every
cycle in a set $\mathcal F$ of simple cycles closes everywhere in
both laws. Put $W_{\mathcal F}=\max_{C\notin\mathcal F}w_C$, with
empty maximum zero. For $\rho$ sufficiently small,
\begin{equation}\label{eq:cycles}
  \left|\Delta p-\sum_{C\notin\mathcal F}w_C\Delta R_C\right|
                   \le K\rho W_{\mathcal F}D .
\end{equation}
Differences use the same order on both sides. The threshold and $K$
depend only on $G'$ and $B$. The lemma applies to finite models and
to local limits, with arbitrary finite vertex fields pulled back
from $G'$.
\end{lemma}

\begin{proof}
Remove the factors $2\cosh h_v$ and $\cosh K_e$ from the partition
function. The remaining pressure is
\[
       M^{-1}\log \E_m\prod_{e'=xy}(1+t_{e'}\sigma_x\sigma_y)
\]
with independent spins and a separate variable initially on each
lifted edge. For complex $|m_v|\le2$ use the polynomials of spin
moments. The logarithm has a uniform domain of analyticity.
Indeed for the expectation $\Pi$ on any subgraph,
$|\Pi/\Pi_{-x}-1|\le1/2$ for sufficiently small edge variables, where
$-x$ deletes a vertex. Induct on the vertex count. In the expansion,
group nonempty connected edge components $F$ containing $x$. With
$q$ edges there are at most $\Delta^{2q}$ choices by a doubled tour,
where $\Delta$ is the maximum degree. The moment is bounded by
$2^{q+1}$ and the residual ratio $\Pi_{-V(F)}/\Pi_{-x}$ by $2^q$ by
successive deletions. The resulting geometric sum proves the claim.
Summing logarithms of the ratios gives a bound linear in vertex count.

Monomials of the logarithm have connected edge support. Restrict
to that support, use Cauchy's bound and distribute the coefficient
equally over its vertices. At degree $l$ the sum of absolute values
per vertex is at most $C_0^l$, since the positive multiplicities
have at most $2^l$ choices for a given support. These contributions
are read from the radius-$l$ ball. After identifying edge variables
by base edge, each coefficient difference $b_\alpha(m)$ of $t^\alpha$
is bounded on the polydisk by $C_1^l\epsilon_l$. This argument also
gives absolute convergence and the coefficient bound on local limits.

Let $F$ now be the support of $\alpha$ on the base. Let $L_v$ denote
linear interpolation in $m_v$ at $-1,1$. Apply the identity
\[
          \sum_{U\subset V(G')}\prod_{v\in U}(1-L_v)
                                      \prod_{v\notin U}L_v=1
\]
to $b_\alpha$. The summand vanishes if all simple cycles of $F[U]$
belong to $\mathcal F$. To see this, set unused edge variables to
zero and fix all spins outside $U$ to signs constant on each fibre.
Only one-site factors and constants remain from the edges incident
to those spins. Within $F[U]$ all fundamental cycles close, so alignment
on a forest gives identical copies of each base component. All
coefficients in question agree. The same computation works locally
on the limiting law, since on the pinned system the active components
are copies of bounded size.

Every remaining summand is divisible by $\prod_{v\in U}(1-m_v^2)$.
On the circles $|m_v|=2$ the interpolation operators are bounded
and every divisor has modulus at least three. Apply the maximum
principle to the quotient. At real fields, multiplying back by
$t^\alpha$ bounds the summand by
\[
                  C_2^l\epsilon_l\,w_C\rho^{l-|C|}
\]
for some simple cycle $C$ of $F[U]$ outside $\mathcal F$.
Here the variance factors at \emph{all} its vertices are retained.

Equality $l=|C|$ requires exactly the edges of $C$, each once.
Set the other variables to zero. For a traversal $e=xy$ use
$T_e(s,t)=(1+m_xs)(1+t_e st)/2$, $s,t=\pm1$. The eigenvalues
$\mu,\nu$ of the circuit product start at $1,0$ and satisfy
$\mu\nu=w_C$. An orbit of length $j$ of the circuit permutation
contributes
\[
          j\log\mu+\log(1+(w_C/\mu^2)^j).
\]
Only fixed points affect the difference at degree $|C|$, giving
$w_C\Delta R_C$. In every remaining term $l-|C|\ge1$.
The cycle lengths are bounded by $|V(G')|$, and there are at most
exponentially many monomials at degree $l$. Summation with
$\epsilon_l\le B^lD$ proves \eqref{eq:cycles}.
\end{proof}

\subsection{When two permutation values suffice}

Suppose the tree and orientations on $G'$ can be chosen so that
each simple cycle uses at most two non-tree edges, and uses them
in opposite directions if there are two. Write $\pi_1,\ldots,\pi_r$
for their permutations and $\pi_0=1$. Every simple return is then
an equality $\pi_i x=\pi_j x$ in these coordinates, up to a change
of the uniform starting point. A fundamental cycle tests the pair
$0,i$.

Draw a bipartite graph with one edge from left $x$ to right $\pi_i x$
for each $0\le i\le r$. Merge coincident edges into one, retaining
their colour set, and call the resulting graph $S$. Let $k$ be
the number of distinct destinations at a uniform left vertex.
Contracting colour zero recovers the sheet graph with fixed-point
loops removed and equal arrows merged. Opposite arrows remain distinct.

\begin{theorem}\label{thm:theta}
Under this cycle condition there is a $\rho_r>0$ depending only
on $r$ such that for $\rho\le\rho_r$ and every finite $\lambda$,
$S$ is a tree almost surely at every maximizer and every typical law.
The log moment has the limit specified in Theorem~\ref{thm:rank}, and
\[
          h^-=h^+=C=\E k-1=1+\beta_1,\qquad \beta_j=0\quad(j\ge2).
\]
\end{theorem}

This includes any cactus and any number $s$ of internally disjoint
paths joining two vertices. In the latter case use one entire path
and cut the others once, orienting them all in the same direction.
The $s$ bipartite matchings are the original paths after alignment.
The construction also works block by block if each cyclic block
has this form, since a simple cycle stays in one block.

\subsection{The count and the cost of changing a matching}\label{sec:counts}

Fix $\theta\in\X_r^\infty$. Take transitive models in shrinking
neighbourhoods realizing $h^+(\theta)$, by Lemma~\ref{lem:count}.
For each $l$ let $b_l$ be the minimum number of edges of $S$ meeting
every simple cycle of length at most $l$. Take the most numerous
stratum for $|E(S)|, b_1,\ldots,b_L$, increasing $L$ slowly so that
there are $\exp(o(M\log M))$ strata. Pass to a subsequence on which
$b_l/M\to c_l$ for each fixed $l$ and put $c_*=\sup_l c_l$.
Replace $S$ by its universal covering tree with the same colour sets
and align colour zero. Denote the law by $T\theta$. This operation
is local by enumeration of non-backtracking paths. The minimum
degree is two on both sides, since a vertex of degree one would give
a whole one-sheet component. Thus the new law is infinite. We claim
\begin{equation}\label{eq:bundles}
     h^+(\theta)\le \E k-1-c_*,\qquad h^-(T\theta)\ge \E k-1 .
\end{equation}

For the upper bound start with $r+1$ independent matchings before
aligning colour zero. Record the partition into coincident colours
at each left vertex. Hide all but one image in each part and also
the representative image on each cut edge for fixed $l$. There are
$(r+1)M-|E(S)|+b_l$ hidden images. Each cut edge has a witness
cycle avoiding the other cut edges, by minimality. Its endpoint
therefore has boundedly many possibilities in the revealed graph.
The other images in a part copy the representative. As in
\eqref{eq:cutcount}, summing over the choices of hidden positions
and partitions costs only $\exp(O_{r,l}(M))$ and the factorials
give one power of $M^{-1}$ per hidden image. Alignment removes one
factor $M!$. Take the limit for fixed $l$, then the supremum.

Conversely, for a transitive approximation with $m$ sheets match
$N$ copies independently across each edge of $S$, keeping all its
colours together. There are $(N!)^{|E(S)|}$ choices before alignment,
which loses at most $(mN)!$. For fixed $m$ and radius the probability
of an exploration collision is $O(1/N)$ by sequential exposure, so
the desired tree ball frequencies hold for a fraction tending to one.
Fill fewer than $m$ remaining sheets and let $N$ grow before improving
the approximation. Lemma~\ref{lem:count} handles transitivity.

The tree and the input agree on a ball of radius $l$ in $S$ unless
the ball contains a cycle of length at most $2l+1$. Its root then
lies within $l$ of the corresponding cut. Reading balls on $G'$
changes the required radius by at most a fixed factor. Hence
$\epsilon_l\le B^l c_*$ for some $B$ depending only on the core.
If $c_*=0$, $S$ is a tree almost surely by the same neighbourhood
bound. The converse follows since a cut can be taken inside the
union of the short cycles.

We also use a finite modification argument. Changing at most $fM$
matching entries gives $\epsilon_l\le B^l f$ by bounded degree.
If applied to a family realizing $h^+(\theta)$ with $f\to f_0$,
this operation costs at most $f_0$ in the upper exponent of some
output accumulation law. Indeed record the changed positions
and old images, at cost $\exp(O(M))M^{fM}$. When working before
tree alignment, use all input labellings and divide output counts
by the same alignment factor. If every accumulation law had smaller
exponent than $h^+(\theta)-f_0$, finitely many open neighbourhoods
of smaller upper count would eventually contain all the outputs,
a contradiction. Uniform pressure gains pass to that law by
continuity. We use connected outputs throughout.

\subsection{Forcing agreements and comparing with chains}

\begin{proof}[Proof of Theorem~\ref{thm:theta}]
Fix an upper maximizer $\theta$. Partition the colours into groups
$\mathcal D$ within which the matchings are known to agree everywhere,
starting with singletons. We keep the same core and effective Ising
parameters throughout. At least two groups remain, by infinitude.
With exactly two groups $S$ is already a bilateral line, since every
vertex has degree two. This includes $r=1$ with no restriction on
the coupling.
Agreements of probability one hold everywhere by root invariance.
They can be imposed exactly in finite approximations realizing the
upper count. Copy the representative of each group, using colour
zero when present. This changes $o(M)$ entries and leaves $o(M)$
orbits. To restore transitivity, in a group not containing zero
cycle the destinations at one source per orbit, simultaneously
in all its colours. Each cut arrow lies on a permutation cycle
so the orbit stays connected upon its removal. These operations
preserve the exponent by the preceding argument.

For distinct groups $I,J$ let $w_{IJ}$ be the sum of $w_C$ over
cycles testing one colour in each group, and let $R_{IJ}$ be their
common return rate. Define
\[
 W=\max_{I\ne J} w_{IJ},\qquad
 \mu=\min_{\varnothing\ne U\subsetneq\mathcal D}
                 \sum_{I\in U,\ J\notin U} w_{IJ}.
\]
Both are positive by the fundamental cycles. Use as $\mathcal F$
the cycles testing two colours within a group. Lemma~\ref{lem:cycles}
gives, for laws respecting the agreements,
\begin{equation}\label{eq:pairweights}
 \left|\Delta p-\sum_{\{I,J\}}w_{IJ}\Delta R_{IJ}\right|
                       \le K\rho W D .
\end{equation}
Take $N=\binom{r+1}2$, $L=(r+1)^2$, $\eta=1/(16NL)$,
$\delta=\eta^N$ and $L_0=8L/\delta$. Increase $K$ to cover all
the ball estimates below, whose constants depend only on the core,
and take $K\rho L_0\le1/4$. There are finitely many cores at fixed
rank, so one threshold suffices.

\smallskip\noindent
\emph{Bounded $\lambda W$.}
If $\lambda W\le L_0$, $T\theta$ preserves every pair agreement
rate. By \eqref{eq:bundles} and \eqref{eq:pairweights} with $D=c_*$,
\[
  h^+(\theta)+\lambda p(\theta)
     \le h^-(T\theta)+\lambda p(T\theta)-c_*/2 .
\]
Maximality gives $c_*=0$.

\smallskip\noindent
\emph{Large $\lambda W$ and a light cut.}
Suppose $\lambda W>L_0$ and $\mu<\delta W$.
There are at most $N$ positive weights including $W$. Some interval
$(\eta b,b)$ with $b=\eta^j W$, $0\le j<N$, contains no weight.
The graph of weights at least $b$ on the groups is disconnected,
since no such edge crosses a minimum cut. Each weight between its
components is at most $\eta b$. Select a component with at least
two groups and a spanning tree in it. In a finite input sum the
numbers of disagreements on the tree edges, calling the total $F$,
and put $f=F/M$.

Make all colours in this component copies of one representative,
using zero if present. Every disagreement with the representative
requires a disagreement along a tree path. At most $rF$ entries
change and the weighted agreement within the component gains at
least $bf$. For $F>0$, if reconnection is needed, choose any component
of the heavy graph not containing zero. In every colour of this
component precompose with the same cyclic permutation of one source
per orbit. For each colour the single cut in each orbit leaves a
return path in that colour. Thus this joins the orbits and preserves
all agreement \emph{rates} within each heavy component. In total at
most $rF+r(rF+1)\le LF$ entries have changed. The only possible loss
is between components, at most $N\eta b Lf=bf/16$.
By \eqref{eq:pairweights} with $D=f$ and $b\ge\delta W$ the pressure
gain is at least $bf/2$.

If $f$ tends to $f_0>0$ this beats the upper count loss $Lf_0$
since $\lambda b>8L$. Thus all groups in the chosen component agree
everywhere at the maximizer. Merge them and repeat. Each merger
reduces the number of groups, leaving at most $N$ pairs. The core and
the ball bound stay fixed, and Lemma~\ref{lem:cycles} is uniform in
$\mathcal F$. Thus the same $K$ and $\rho_r$ work at every step.

\smallskip\noindent
\emph{Large $\lambda W$ and no light cut.}
Suppose $\lambda W>L_0$ and $\mu\ge\delta W$. At a left root partition
the groups by common destination, giving a partition $P$ into $k\ge2$
parts. The weight across parts is at least $k\mu/2$, by adding the
cuts of the individual parts. For any two-part partition there is a
homogeneous chain having this partition everywhere. Set the part
containing zero to the identity and use one long cycle for all
other colours. Both exponents of the limiting law are one by
\eqref{eq:bundles} and Lemma~\ref{lem:count}.

Write $e=\E(k-2)$. Choose the chain of $P$ when $k=2$, and of a
minimum cut otherwise. Mix these chains with the resulting frequencies
to obtain $\xi$. The gain in weighted agreement is at least $\mu e/2$.
Also $\epsilon_l\le B^l e$. Indeed the right and left mean degrees
agree, so each side has branching probability at most $e$.
Adjacent degree-two vertices have the same partition, determined by
their common colour set and its complement. Without a nearby branch
the ball agrees with the chain, since a closed chain would be an
entire finite component. A union bound over paths proves the estimate.
Hence $p(\xi)-p(\theta)\ge\mu e/4$ by \eqref{eq:pairweights}, while
$h^+(\theta)\le1+e$. Since $\lambda\mu>8L$, a best chain beats
$\theta$ unless $e=0$. In this last case $S$ is a bilateral line.

Thus in all cases $S$ is a tree and $T\theta=\theta$. Both counts
equal $\E k-1$ by \eqref{eq:bundles}. Contract colour zero and retain
the least colour on each remaining edge to get a treeing of this cost.
Use \eqref{eq:treebetti} and then \eqref{eq:compact} to get the
invariants, convergence and the assertions about typical limits.
For each fixed length bound the event that a positive fixed fraction
of vertices lie on such short cycles of $S$ has probability at most
$\exp(-\Omega(M\log M))$, since its defining statistic is local.
\end{proof}

\section{The tetrahedron and cycle rank three}\label{sec:tetra}

We first treat a core $G'=K_4$ with its effective parameters. A star
as spanning tree leaves three non-tree edges on a triangle. A path
leaves three forming another path, which can be completed to a square.
Thus Theorem~\ref{thm:theta} does not apply. We work on all four
vertex fibres, with the weights of Lemma~\ref{lem:cycles}.

\subsection{Four triangles and one square}

Keep the four triangles and a single square $Q$ of greatest weight
among the three squares, breaking ties arbitrarily. Call this family
$\mathcal A$. Write $w_1\ge w_2$ for its two largest weights, counted
with multiplicity, and $C_1$ for one heaviest cycle.

Each omitted square has weight at most $\rho w_2$. Indeed two squares
have weights $abcd,abef$ in the edge weights $u_e$, where $a,b$ are
opposite edges. The two triangles through $a$ have product of weights
$a^2cdef$, and likewise for $b$. Thus two distinct triangles have
weights at least $a\sqrt{cdef}$ and $b\sqrt{cdef}$, respectively.
The smaller square weighs at most $ab\sqrt{cdef}$. Compare each
omitted square with $Q$. Consequently we may sum only over
$\mathcal A$ in \eqref{eq:cycles}, at the expense of increasing $K$,
with error at most $K\rho w_1 D$ in general and $K\rho w_2 D$ if
$C_1$ closes everywhere in both laws. Indeed each omitted return
difference is at most $\epsilon_4$.

In a connected cover with more than one sheet take the union of
the edges of all one-turn closed lifts from $\mathcal A$. Its
connected components, including unused vertices, are the blocks
\begin{equation}\label{eq:tetblocks}
     \text{one vertex},\qquad \text{a triangle},\qquad Q,\qquad
                  D_e=K_4-e\quad\text{(a diamond)} .
\end{equation}
Each projects injectively. For triangles this is the argument of
\cite[Lemma 2.2]{W4}. Two meeting triangles share an edge by degree
three and have distinct remaining colours. A further triangle
meeting their diamond must join its terminals, giving a forbidden
one-sheet component. Two closed lifts of $Q$ meeting at a vertex
coincide. A triangle meeting a closed $Q$ shares a path of length two
with it, since the common base path contains every vertex of that
triangle and lifts uniquely. Its third edge is a diagonal, closing
another triangle. These arguments also apply on infinite orbits.

Write $i,s,j_e$ for the numbers per sheet of isolated triangle blocks,
square blocks and diamonds of type $e$. In a local law these are
the sums of the corresponding vertex probabilities over the four
fibres divided by the block size. Put
\[
        j=\sum_e j_e,\qquad d=i+s+2j,\qquad 3i+4s+4j\le4 .
\]
Thus $d$ counts internal cycle rank per sheet. Contract the blocks,
keeping all external edges, including loops and parallel edges.
Call this graph $S$ and record the block and attachment data at
each vertex. Its minimum degree is two.

\begin{proposition}\label{prop:tetra}
For $\rho$ sufficiently small, uniformly in the fields and coupling
ratios, at all maximizers and typical limits $S$ is a tree almost
surely and
\begin{equation}\label{eq:tetcount}
        h^-=h^+=C=3-d=1+\beta_1,\qquad \beta_l=0\quad(l\ge2).
\end{equation}
The normalized log moment converges. If $\lambda w_2\ge16$, the
maximizers are exactly the mixtures of the maximum-pressure bilateral
chains of identical diamonds.
\end{proposition}

\subsection{Counting after contraction}

For an infinite law $\theta$, lift the decorated $S$ to its universal
covering tree and restore the blocks, rooting at the original place
inside the root block. Write $T\theta$ for the result. It preserves
all the retained returns. A new simple cycle using an external edge
would project to a closed trail in a tree. With $c_*$ defined by the
short-cycle cuts of Section~\ref{sec:counts}, now in this $S$, we have
\begin{equation}\label{eq:tetcut}
    h^+(\theta)\le3-d-c_*,\qquad h^-(T\theta)\ge3-d,\qquad
                       \epsilon_l\le B^l c_* .
\end{equation}

Indeed stratify also by the finitely many block counts $n_B$.
For each block type $B$ with $v_B$ vertices and $e_B$ internal edges,
the type includes all base colours. Before alignment the blocks can
be placed in at most $M^{4M}/\prod_B n_B!$ ways. The probability of
the prescribed images is at most
$\exp(O(M))M^{-\sum_B e_B n_B}$, since prescribing $a$ images of a
matching costs $1/(M)_a\le e^M M^{-a}$ with $(M)_a$ the falling
factorial. As $\sum_B v_B n_B=4M$, this gives
$\exp(O(M))M^{-dM}$. Conditional only on the internal images, each
remaining matching is uniform on its unused ends. Hiding an external
cut of size $b_l$ costs another $\exp(O_l(M))M^{-b_l}$ by the witness
argument, with the endpoints of a loop in the same block. There is
no conditioning on maximality of the specified blocks. Aligning
three tree matchings leaves exponent $3-d-c_*$.

For the reverse construction take an $m$-sheeted model with internal
rank $md_m$. On $N$ copies match freely along a spanning tree inside
each block and transport the other internal edges by these matchings.
Match independently on every external edge. Of the $(N!)^{6m-md_m}$
wirings, a fraction tending to one has the required tree ball
frequencies for fixed $m$ and radius by the exposure argument of
Section~\ref{sec:counts}. Divide by at most $((mN)!)^3$, fill the
remainder and take limits in the same order. This proves attainability
and the lower bound. The ball estimate follows from the cut as
before, since the blocks have bounded size. In particular
$c_*=0$ forces $S$ to be a tree.

\subsection{Separating the two largest weights}

\begin{proof}[Proof of Proposition~\ref{prop:tetra}]
Take $\delta=1/128$, $L_0=16/\delta$, and choose $\rho$ so small
that $K\rho L_0\le1/2$ for all the estimates below. Fix a maximizer
$\theta$.

\smallskip\noindent
\emph{Forcing one cycle.}
If $w_2<\delta w_1$ and $\lambda w_1\ge16$, then $R_{C_1}=1$.
In a finite connected input let $F=M(1-R_{C_1})>0$ and $f=F/M$.
Make one matching of $C_1$ agree with transport along its complementary
path, changing exactly $F$ entries. If necessary reconnect the at
most $F+1$ components by cycling destinations of one lift per component
of a fixed edge outside $C_1$. Every base edge lies on a cycle, so
a single lift can be cut without disconnecting its component, by
following the lifted circuit until it returns. There are at most
$3F$ changes in total. Each other simple return can lose at most
$3f$ since the cycle uses each base edge at most once. Hence the
pressure gain is at least
\[
             (w_1-18w_2-K\rho w_1)f\ge w_1 f/2 .
\]
By Section~\ref{sec:counts} this beats the count loss of at most
$3\lim f$ if the limiting disagreement is positive.

\smallskip\noindent
\emph{Bounded second weight.}
If $\lambda w_2<16$ and $\lambda w_1\le L_0$, compare with $T\theta$
using the retained returns and error $K\rho w_1 c_*$. If instead
$\lambda w_1>L_0$, the forcing just proved applies and the error
is $K\rho w_2 c_*$. In either case \eqref{eq:tetcut} gives a gain
of at least $c_*/2$ for the lower objective at $T\theta$ over the
upper objective at $\theta$. Hence $c_*=0$.

\smallskip\noindent
\emph{Large second weight.}
Suppose $\lambda w_2\ge16$. Let $\tau_e$ denote the bilateral chain
of $D_e$ blocks joined across their missing colour. Finite rings
approximate it and both counts are one by \eqref{eq:tetcut}.
Set $p_*=\max_e p(\tau_e)$ and $y=1-j$. We claim
\begin{equation}\label{eq:tetgap}
                       p(\theta)\le p_*-\tfrac12 w_2 y .
\end{equation}
Compare with $\xi=\sum_e j_e\tau_e+y\tau_{e_*}$, choosing $e_*$
below. Adjacent diamonds have the same type since the joining edge
specifies the missing colour at both ends. A finite ring would be
a finite component. In each fibre the probability of lying outside
the diamonds is $y$. Coupling the type at the root first, a union
bound over paths therefore gives $\epsilon_l\le B^l y$.

If $w_2\ge\delta w_1$, maximize $\sum_{C\in\mathcal A,\ C\subset D_e}w_C$
at $e_*$. The sum is at least $w_1+w_2$ since any two retained
cycles fit into a diamond. Outside the diamonds, the mass available
in each fibre after removing the $s$ squares is $y-s$. Each isolated
triangle type has density at most $y-s$, and their total is at most
$4(y-s)/3$. Charge the heaviest triangle first. The retained return
weight outside the diamonds is at most
\[
        s w_1+(y-s)(w_1+w_2/3)\le y(w_1+w_2/3).
\]
Thus the gain is at least $2w_2y/3$ before the error
$K\rho w_1 y\le K\rho w_2 y/\delta$.

If $w_2<\delta w_1$, then $C_1$ closes everywhere. Every diamond
contains it, and outside the diamonds it is the only retained return.
Indeed any other retained cycle shares a vertex colour with $C_1$,
so any closed lift meets a closed lift of $C_1$. Choose $D_{e_*}$
containing both heaviest cycles. The gain is at least $w_2 y$
before the error $K\rho w_2 y$. This proves \eqref{eq:tetgap}.

As $h^+(\theta)\le3-2j=1+2y$, the best chain wins strictly for $y>0$.
If $y=0$ the law is a mixture of chains. Every such mixture is
attainable by disjoint unions and reconnection, with both exponents
one by \eqref{eq:tetcut}. Affinity of pressure now gives the asserted
description of all maximizers.

In every case $S$ is a tree and $T\theta=\theta$, so both counts
equal $3-d$. Expand the marked relation by a uniform choice of one
of the four vertex colours. Keep all external edges and a fixed
spanning tree in each block, chosen by the base colours. This is
a treeing of cost $(6-d)/4$. Restriction to a single colour gives
the sheet relation, as each sheet has one vertex of that colour.
By \cite[Proposition II.6 and Lemma II.8]{G1} it is treeable with
cost $1+4((6-d)/4-1)=3-d$. Equations \eqref{eq:treebetti} and
\eqref{eq:compact} complete the proof. As in the preceding section
a positive density of vertices on bounded cycles after contraction
is exponentially unlikely on the $M\log M$ scale.
\end{proof}

\subsection{A square phase at zero field}\label{sec:square}

Let $H=0$ and keep the weak-coupling hypothesis of
Proposition~\ref{prop:tetra}. Put $p_0=|V(G)|\log2+\sum_{e\in E(G)}
\log\cosh J_e$ on the original base. The effective $t_e$ is the
product along its path. On $K_4$ define
\[
 A_C=\log(1+w_C),\quad A=\max_C A_C,\qquad
 D_e^*=\log\Big(1+\sum_{C\subset D_e}w_C\Big),\quad D=\max_e D_e^* .
\]
Here we sum over \emph{all} three simple cycles of the diamond,
including its square whether retained or not. In particular $D>A$.

\begin{corollary}\label{cor:square}
For a core $K_4$ at zero field under the weak-coupling assumption
of Proposition~\ref{prop:tetra},
\begin{equation}\label{eq:three}
 \lim_M\frac{\log \E_0 Z_X^{q_M}}{M\log M}
     =\lambda p_0+\max\{0,\lambda A-1,\lambda D-2\}.
\end{equation}
There is an open interval on which the middle term wins precisely
when $D<2A$.
\end{corollary}

\begin{proof}
In the even-subgraph expansion, a path is used in full or not at
all, and no pendant edge occurs. At a maximizer, internal even
subgraphs give a product lower bound. For the upper bound, while
an external edge remains, remove a simple cycle through such an
edge. The internal remainder and the set of removed cycles determine
the subgraph. Hence the error in the logarithm is bounded by the
sum of weights of simple cycles using an external edge. For each
fixed length their number is $o(M)$ by the tree conclusion of
Proposition~\ref{prop:tetra}. For lengths $l>L$ the sum per sheet
is at most $4\sum_{l>L}(3\rho)^l$. Thus $p-p_0$ is exactly the
sum per sheet of $A_C$ for single-cycle blocks and $D_e^*$ for
diamonds. Combine this with \eqref{eq:tetcount}.

It remains to check that packing triangles cannot improve the answer.
Order their gains $a_C=\lambda A_C-1$ as $a_1\ge\cdots\ge a_4$.
With $v=1-s-j$, each type has density at most $v$ and the total
is at most $4v/3$. If $a_2\le0$ the contribution is at most
$v(a_1)_+$. Otherwise it is at most $v(a_1+a_2/3)$, and the diamond
containing the first two has gain strictly larger than $a_1+a_2$.
Indeed its square has weight equal to the product of the two triangle
weights divided by $t_f^2$ for their common edge $f$. This gives
the upper bound.

For the three lower bounds use the free tree, a single heaviest
cycle closed everywhere, and a best diamond chain. For the middle
law include all but one edge of the cycle in the spanning tree,
fix the remaining matching to the identity and choose the other
two letters independently uniformly. Every other simple cycle uses
at least one of the free letters exactly once. The limit has no
other simple base returns and contraction gives a tree. Indeed the
graph in one sheet is unicyclic and the remaining edges connect
sheets according to a free tree. The counts follow from
\eqref{eq:tetcut}. Comparing the three lines proves the assertion.
\end{proof}

For uniform $t$ we recover the connected leading term of
\cite[Theorem A]{W4} since $D=\log(1+2t^3+t^4)>2\log(1+t^3)=2A$.
Now put $t$ on the four edges of a square and $t^4$ on its diagonals.
The triangles weigh $t^6$ and the other squares $t^{10}$. For
sufficiently small fixed $t>0$,
\[
     A=\log(1+t^4),\qquad D=\log(1+t^4+2t^6)<2A.
\]
For $1/A<\lambda<1/(D-A)$ only the square term wins.
All triangle gains are negative since $D-A>\log(1+t^6)$.
Equality in the upper bound forces the square blocks to cover
all vertices. After contracting them the two diagonal matchings
form the free two-generator tree. This specifies a unique law,
with $C=2$ and $\beta_1=1$. In star coordinates each generator
moves the root almost surely, yet a reduced two-letter word fixes it.
Deleting fixed-point loops alone cannot produce a tree.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,vertex/.style={circle,fill=ink,inner sep=1.9pt},
    edge/.style={draw=lagoon,line width=1.3pt},
    ext/.style={draw=ink!78,line width=.8pt,dash pattern=on 2.2pt off 1.6pt},
    phase/.style={font=\small\bfseries,text=ink},
    transition/.style={->,>=stealth,draw=ink!75,line width=.65pt}]
\begin{scope}[xshift=-5.55cm]
\foreach \ang in {90,210,330}{\draw[ext] (0,0)--(\ang:1.22);}
\node[vertex] at (0,0) {};
\node[phase] at (0,2.06) {Free tree};
\node at (0,-2.02) {$0$};
\end{scope}
\begin{scope}
\draw[edge] (-.82,0)--(0,.82)--(.82,0)--(0,-.82)--cycle;
\foreach \ang in {0,90,180,270}{
 \draw[ext] (\ang:.82)--(\ang:1.60);
 \node[vertex] at (\ang:.82) {};
}
\node[phase] at (0,2.06) {Square};
\node at (0,-2.02) {$\lambda A-1$};
\end{scope}
\begin{scope}[xshift=5.55cm]
\foreach \ang in {0,180}{\draw[ext] (\ang:.82)--(\ang:1.60);}
\draw[edge] (-.82,0)--(0,.82)--(.82,0)--(0,-.82)--cycle;
\draw[rust,line width=1.2pt] (0,.82)--(0,-.82);
\foreach \ang in {0,90,180,270}{\node[vertex] at (\ang:.82) {};}
\node[phase] at (0,2.06) {Diamond chain};
\node at (0,-2.02) {$\lambda D-2$};
\end{scope}
\draw[transition] (-3.55,0)--node[above=2pt,text=ink,font=\small] {$1/A$}(-2.00,0);
\draw[transition] (2.00,0)--node[above=2pt,text=ink,font=\small] {$1/(D-A)$}(3.55,0);
\end{tikzpicture}
\caption{Phases and gains per sheet as $\lambda$ increases in the $t,t^4$
example. Dashed edges join distinct blocks. The square has four such
edges. Closing one weak diagonal leaves two external edges per diamond.}
\label{fig:square}
\end{figure}

\subsection{Exhaustion of the cores}

\begin{proof}[Proof of Theorem~\ref{thm:rank}]
Before suppressing paths, split at cut vertices. Ranks add, spanning
trees fit together and each simple cycle stays in one block.
Grow a two-connected block from a cycle by adding missing edges
between old vertices or paths through unused components. Each such
component has two distinct old neighbours by two-connectivity.
Each addition raises the rank by one, so a rank-two block consists
of three paths between two vertices. Unless a block has rank three,
Theorem~\ref{thm:theta} applies.

In a rank-three block let $x,y$ be the ends of the three paths and
$u,v$ those of the last addition. If $u,v$ are interior to different
paths, the block is a subdivision of $K_4$ and
Proposition~\ref{prop:tetra} applies. Otherwise order them on one
path as $x,u,v,y$. This gives two $x,y$ paths and two $u,v$ paths
with links $xu,vy$ of possibly zero length. Keep both links and one
path. Cut each of the other three paths once from left to right to
obtain a spanning tree. Every simple cycle takes two paths in opposite
directions, possibly using the links. Thus Theorem~\ref{thm:theta}
applies after transferring the cuts to the core. Take the smallest
of the finitely many thresholds.
\end{proof}

\section{Bridge criteria and the universal tree}\label{sec:bridges}

On the original simple base $G$ allow arbitrary positive couplings.
For $e=uv$ and $x\in\{u,v\}$ put $h=|H|$, $t_f=\tanh J_f$ and
\[
 m_{x:e}=\tanh\Big(h+\sum_{f\ni x,\ f\ne e}
                            \atanh(t_f\tanh h)\Big),\qquad
 U_{x:e}=\tanh\Big(h+\sum_{f\ni x,\ f\ne e}J_f\Big).
\]
With $e$ omitted, $m_{x:e}$ is the magnetization at the centre of
the star at $x$ and $U_{x:e}$ bounds the absolute conditional mean. Set
\begin{equation}\label{eq:be}
 b_e=\log\frac{1+t_e U_{u:e} U_{v:e}}{1+t_e m_{u:e} m_{v:e}},
 \qquad W=\{e:\lambda b_e<1\},\qquad G_*=(V(G),E(G)\setminus W).
\end{equation}
Since $U_{x:e}<1$, we have $0\le b_e<\log(1+t_e)<\log2$.
The test is inconclusive at $\lambda b_e=1$.

\subsection{Completing a single matching}

Remove $b$ lifts of one fixed colour $e$. For any two completions
of the partial matching,
\begin{equation}\label{eq:completions}
                         |\log Z_1-\log Z_2|\le b b_e .
\end{equation}
Indeed restoring one edge $ij$ adds
$\log\cosh J_e+\log(1+t_e\langle\sigma_i\sigma_j\rangle)$ to
$\log Z$. Before restoration there is no direct edge between its
endpoints by simplicity of the base. Conditional on all other spins
they are independent and their absolute means are bounded by the two
$U$'s. For the lower bound, reverse spins if necessary. At nonnegative
fields the two-point expectation is at least the product of the means,
each at least its value on the incident star with $e$ omitted, by
ferromagnetic monotonicity (proved in Section~\ref{sec:positivity}).
Only edges of colour $e$ were removed, so both stars retain all
other edges. They can be used separately even if they share neighbours.
All increments therefore lie in a common interval of width $b_e$.

Fix a length bound $L$ and a colour $e\in W$. Choose a minimum set
of $e$-edges meeting all simple cycles of length at most $L$ that
contain this colour. Each chosen edge has a witness cycle avoiding
all the other chosen edges. In particular deletion of the entire
set preserves connectivity. If at least $\eps M$ lifts of $e$ lie
on such cycles then the set has size $b\ge c_L\eps M$ for some
$c_L>0$, since each of those lifts lies within $L$ of the set.

Fix the hidden sources in advance and reveal everything else. If
the remaining graph is connected, all $b!$ completions are connected.
Otherwise the chosen sources cannot be such a cut. For each source
the witness condition allows at most $C_L$ endpoints, by bounded
degree. By \eqref{eq:completions} the conditional probability of the
cut event in the tilted model is at most
\[
                             \frac{C_L^b}{b!}\exp(q_M b b_e).
\]
Sum over at most $2^M$ choices of sources. As $\lambda b_e<1$ this
gives $\exp(-\Omega(M\log M))$ for any fixed $\eps>0$. Taking the
countably many $L$ and moving the root proves the bridge assertion
at typical laws.

For upper maximizers a separate count avoids any assumption on the
limit of the log moment. Suppose such a bounded-cycle density is
positive at $\theta$. Use connected inputs realizing its upper
count and stratify by $b$ so that $b/M\to\alpha>0$ along a most
numerous subsequence. Each input produces $b!$ outputs, with at
most $2^M C_L^b$ preimages per output by recording hidden sources
and witness-compatible images. The alignment factors cancel.
By the accumulation argument in Section~\ref{sec:counts} and
\eqref{eq:completions}, some output limit $\xi$ satisfies
\[
        h^+(\xi)\ge h^+(\theta)+\alpha,\qquad
        p(\xi)\ge p(\theta)-\alpha b_e .
\]
The objective increases by at least $\alpha(1-\lambda b_e)>0$.
This proves the first assertion of Theorem~\ref{thm:bridges}.
When $W=E(G)$ every edge is a bridge, leaving only the universal
cover. This holds in particular for $\lambda\le1/\log 2$.

\subsection{Splitting the higher Betti numbers}\label{sec:split}

For each component $B$ of $G_*$, choose a vertex in $B$ and root
uniformly over it. Follow only edges over $B$ and form the corresponding
sheet law $\theta_B$, allowing finite orbits and isolated vertices.
For any law $\theta$ in which all lifts of $W$ are bridges,
\begin{equation}\label{eq:split}
             \beta_j(\theta)=\sum_B\beta_j(\theta_B),\qquad j\ge2 .
\end{equation}
There is no assumption that $\theta_B$ maximizes a pressure on $B$.

Here are details of the dimension calculation. Expand each sheet
over $V(G)$ using a uniform choice of vertex colour. Split each
independent diffuse mark into a vector of independent uniform marks,
one per vertex, by a measure-space isomorphism. Denote the expanded
relation by $R$ and the subrelation obtained by deleting the bridges
over $W$ by $S$. On each $S$-class form the flag complex $K_m$
whose edges join pairs at retained distance at most $m$. On an
$R$-class take their disjoint union and attach the deleted bridges
as one-cells only, giving $L_m$. The complexes are uniformly locally
bounded at each scale. Their increasing unions are contractible on
the respective classes, being full simplices or trees of full
simplices joined by edges.

Let $D_j(K;m,n)$ be the dimension of the closed image on reduced
$\ell^2$-homology from stage $m$ to $n\ge m$. By
\cite[Proposition 3.9 and Theorem 3.13]{G2} the Betti number is
$\lim_m\lim_n D_j(K;m,n)$, and likewise for $L$. In degrees $j\ge2$
the cycles and boundaries involve only the retained complexes.
Even the boundary of a two-simplex has no bridge coordinate.
The closed-image projections thus act blockwise and give identical
dimensions at every pair of stages. Indeed assign each simplex to
its least marked vertex and integrate the corresponding diagonal
entries at the root. The assigned simplices and entries are unchanged.
This also explains why forgetting the exterior of a retained class
has no effect. The forgetful map is bijective on each class because
the remaining marks distinguish the vertices, and the diagonal
entries depend only on that marked class. Its pushforward uses the
independent vertex marks over $B$.

By compression \cite[Theorem 5.3]{G2}, the contribution on the
part over $B$ with normalized measure is $\beta_j(\theta_B)/|V(B)|$.
Multiply by its mass $|V(B)|/|V(G)|$, sum and restrict $R$ back
to one colour, multiplying by $|V(G)|$. This gives \eqref{eq:split}
also for infinite values.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:bridges}]
Suppose every remaining component has rank at most one. Let $l_B$
be the length of the root orbit under transport around its unique
cycle, with $l_B=\infty$ for a tree or an infinite orbit. Then
\[
          d=\sum_B\E(1/l_B),\qquad h^-=h^+=C=r-d=1+\beta_1 .
\]
Indeed each finite lifted circuit contributes one cycle. Delete
one edge of a designated colour with least source mark on each
such circuit. Together with all bridges this leaves a treeing on
the expanded space, of cost $(|E(G)|-d)/|V(G)|$. Restriction as in
Proposition~\ref{prop:tetra} gives the cost and Betti numbers.

For the lower count take a transitive approximation on $m$ sheets
with $a_m$ such finite circuits in total. Truncation of $1/l_B$
gives $a_m/m\to d$. Match $N$ copies freely on all lifted edges
except one per finite circuit, on which the matching is determined
by requiring trivial transport of copy labels around that circuit.
This gives $(N!)^{m|E(G)|-a_m}$ choices before alignment. A ball
with no simple cycle using $W$ is preserved under every choice,
since its closed walks are generated by the retained circuits
and backtracks. At fixed radius the exceptional fraction vanishes
as $m$ grows. Divide by at most $((mN)!)^{|V(G)|-1}$, fill the
remainder, and let $N$ grow first. Lemma~\ref{lem:count} gives
$h^-\ge r-d$ by this construction and $h^+\le C$. Now apply
\eqref{eq:compact} to conclude.
\end{proof}

On $K_4$ deletion of any two edges leaves a connected graph of
rank one. Thus a counterexample on this base requires at least
five edges with $\lambda b_e\ge1$. If there are exactly five,
\eqref{eq:split} concentrates all higher Betti numbers on a diamond.

\subsection{Sharpness with only one coupling specified}

\begin{corollary}\label{cor:sharp}
Fix any base of rank $r\ge2$ and an edge $e$ on a simple cycle.
With only $t_e=\tanh J_e$ specified, the exact range guaranteeing
that all lifts of $e$ are almost surely bridges for all remaining
positive couplings and all finite common fields is
\[
                           \lambda\log(1+t_e)\le1 .
\]
The guarantee applies at every maximizer and every typical law.
Consequently the range guaranteeing the universal tree uniformly
over all couplings and fields on this fixed base is exactly
$\lambda\le1/\log 2$.
\end{corollary}

\begin{proof}
Sufficiency, including equality, follows from \eqref{eq:be}.
Otherwise take $H=0$, a simple cycle $C$ through $e$, and a spanning
tree containing $C-e$. Choose the other couplings on $C$ sufficiently
large but finite that $A=\log(1+\prod_{f\in C}t_f)>1/\lambda$.
Fix the remaining tree couplings arbitrarily. Temporarily set the
other $r-1$ non-tree couplings to zero.

Compare the free tree with the law fixing the letter of $e$ and
using a free tree for the other $r-1$ letters. Both are attainable
by taking the moving letters independently uniform and forcing one
to be a single cycle, as in Section~\ref{sec:tree}. Both have infinite
orbits, with exponents $r$ and $r-1$ by \eqref{eq:treecount}.
The second gains exactly $A$ in pressure. Indeed one orbit of
length $l$ around $C$ contributes $1+(\prod_{f\in C}t_f)^l$
to the even-subgraph factor. In the free law the number of orbits
per sheet tends to zero by truncation, whereas in the second law
each sheet contributes a fixed point.

Restore the $r-1$ couplings at a common value $\epsilon>0$.
Each pressure changes by at most $(r-1)\epsilon$. Take
$\lambda(A-2(r-1)\epsilon)>1$ and
$\lambda\log(1+\tanh\epsilon)<1$. The second law then beats
the free tree even with its lower exponent. By \eqref{eq:compact}
the free tree is neither maximizing nor typical. All restored
edges are bridges by Theorem~\ref{thm:bridges}. If all lifts of
$e$ were bridges too, the remaining edges over the spanning tree
could carry no cycle, a contradiction. Finally for each
$\lambda>1/\log 2$ one may choose $t_e<1$ with
$\lambda\log(1+t_e)>1$.
\end{proof}

In this example the retained graph has rank at most one in each
component. Higher Betti numbers still vanish after the universal
tree has ceased to be selected.

\section{A strict comparison for a varying base}\label{sec:quotient}

We need a quantitative form of the cover bound of
Ruozzi \cite[Theorems 3.8 and 4.1]{R}. Both the size of the base
of the covering map and its degree may grow. The fields on that
base may have either sign. The pullback condition on the fields
will be essential.

\begin{proposition}\label{prop:strict}
Let $B$ be finite and simple with bounded maximum degree and
couplings in a fixed compact
subinterval of $(0,\infty)$. Let $\pi:A\to B$ be a $d$-sheeted
cover with couplings and fields pulled back from $B$, where the
fields on $B$ are bounded in absolute value. Let $\cC$ be a family
of vertex-disjoint simple cycles of length at most $L$ in $B$.
For $C\in\cC$ let $d_C$ count the points moved by its monodromy
on a fibre. There exists $c_L>0$ depending only on $L$ and the
specified bounds such that
\begin{equation}\label{eq:strictcover}
                  d\log Z_B-\log Z_A\ge c_L\sum_{C\in\cC} d_C .
\end{equation}
No connectedness is required.
\end{proposition}

\subsection{A sum over one fibre}

For a function of bits write $\Delta_{ij}\alpha$ for the mixed
difference $\alpha_{11}+\alpha_{00}-\alpha_{10}-\alpha_{01}$ with
all other bits fixed. Nonnegativity for every pair is supermodularity.
A positive weight is log-supermodular if its logarithm is supermodular.
This property is preserved by products and by summation over a bit.
For the latter, let $a_i,b_i$ be the values at two configurations
and $c_i,d_i$ those at their meet and join, where $i$ denotes the
bit to sum. The diagonal inequalities are $a_i b_i\le c_i d_i$.
Each of $a_0b_1,a_1b_0$ is at most $c_0d_1$ and their product is
at most $c_0d_1 c_1d_0$. Hence their sum is at most
$c_0d_1+c_1d_0$, by expanding the product of their differences
from $c_0d_1$. Positive product weights on summed bits are allowed.
A uniform lower bound $\Delta_{ij}\log w\ge\eta$ also survives
summation over other bits. Factor out
$\exp(\eta x_i x_j)$, sum the remaining log-supermodular weight,
and restore the factor.

\begin{lemma}\label{lem:fibre}
Let $K\ge0$, $K\ge a_1\ge\cdots\ge a_d\ge-K$, and let $\alpha$
be supermodular on subsets of $[d]$ with
$\alpha(S)\le\sum_{i=1}^{|S|}a_i$ for every $S$.
Suppose $\Delta_{ij}\alpha\ge\eta>0$ on $b$ disjoint pairs for all
values of the remaining bits. Then
\[
  \sum_{S\subseteq[d]}e^{\alpha(S)}
       \le(1-\kappa)^b\prod_{i=1}^d(1+e^{a_i}),\qquad
   \kappa=(1+e^K)^{-2}(1-e^{-\eta/2}).
\]
\end{lemma}

\begin{proof}
There is a vector $x$ in the convex hull of permutations of $a$
such that $\alpha(S)\le\sum_{i\in S}x_i$ for every $S$.
Otherwise separation from the translated positive orthant would
give nonnegative $\lambda_S$ and $t_i=\sum_{S\ni i}\lambda_S$ with
$\max_x t\cdot x<\sum_S\lambda_S\alpha(S)$. Order coordinates by
decreasing $t_i$ and let $T_i$ be the first $i$ coordinates.
By increasing differences, the contribution of an element of $S$,
added in this order, is at most the corresponding increment along
the chain $T_i$. Consequently, with $t_{d+1}=0$,
\[
 \sum_S\lambda_S\alpha(S)
 \le \alpha(\varnothing)\left(\sum_S\lambda_S-t_1\right)
          +\sum_{i=1}^d(t_i-t_{i+1})\alpha(T_i)
 \le\sum_{i=1}^d t_i a_i=\max_x t\cdot x,
\]
a contradiction.

Average $U(S)=\exp(\alpha(S)-\sum_{i\in S}x_i)\le1$ over independent
bits with log odds $x_i$. If the current upper bound is $A$, at
least one of $U_{10},U_{01}$ at the next designated pair is at most
$Ae^{-\eta/2}$. Its probability is at least $(1+e^K)^{-2}$.
Averaging over that pair lowers the bound by a factor $1-\kappa$.
The remaining mixed difference bounds persist by the preceding
observation. Finally
$\sum_i\log(1+e^{x_i})\le\sum_i\log(1+e^{a_i})$ by convexity.
\end{proof}

\subsection{Elimination and short returns}

\begin{proof}[Proof of Proposition~\ref{prop:strict}]
Keep a vertex $v_C$ on each chosen cycle until all other vertices
have been summed out. Eliminate one base vertex and its entire fibre
at a time. At each stage bound the partial weight upstairs by a scalar
times the product of $d$ partial weights downstairs, using the $i$-th
largest remaining spin in each fibre for column $i$. Initially the
scalar is one. Sorting maximizes the number of agreements across each
matching and preserves all field terms.

Let the current scalar be $D$. At a vertex $v$, fix all other
remaining fibres. Let $g(S)$ be the partial weight upstairs with
plus spins exactly at $S$ in the fibre of $v$, and $f_i(\pm)$ the
two partial weights downstairs in column $i$. Apply
Lemma~\ref{lem:fibre} with
\[
 \alpha(S)=\log g(S)-\log D-\sum_i\log f_i(-),\qquad
                    a_i=\log(f_i(+)/f_i(-)).
\]
The partial-sum inequalities are the induction hypothesis.
Log-supermodularity gives the required supermodularity and the
decreasing order of the log odds, because the other spins are
ordered. Each $|a_i|$ is bounded by twice the field bound plus
twice the incident coupling sum, term by term before summation.
The lemma with $b=0$ thus advances the induction.

At $v_C$ each move $i\mapsto j\ne i$ gives a lifted path whose
interior has already been eliminated. Take a shortest path between
its ends in the subgraph induced by its vertices. It has no chord.
Freeze the outside spins and sum its interior. The two-spin table
has positive determinant by the transfer matrix product.
The path length is at most $L$ and the effective fields lie in a
fixed compact interval, so the log cross ratio is at least
$\eta_L>0$. Summing any other eliminated spins preserves this lower
bound. From each nontrivial permutation cycle choose disjoint adjacent
pairs, obtaining at least $d_C/3$ pairs in all. The lemma improves
the scalar by at least the factor $(1-\kappa)^{d_C/3}$.
Vertex-disjointness ensures that the protected vertices of other
cycles do not obstruct these eliminations. Multiplication gives
\eqref{eq:strictcover}.
\end{proof}

\begin{corollary}\label{cor:strict}
Under the covering and return assumptions of Theorem~\ref{thm:B},
there is a $\delta>0$ such that for all large $l$ and all fields
within a fixed bound on $B_l$,
\[
 \log Z_{A_l}(\pi_l^* h)
       \le d_l\log Z_{B_l}(h)-\delta M_l ,
\]
where $d_l$ is the degree of $\pi_l$ and $M_l$ is the degree of $A_l$
over $G_0$.
\end{corollary}

\begin{proof}
Represent the fixed word by a walk of length $L$ at a base vertex.
For each starting point $x$ upstairs in $B_l$ where this walk closes
let $d_x$ count its moved lifts in $A_l$. The sum is
$M_l(R_{B_l}(w)-R_{A_l}(w))$, bounded below by a positive multiple
of $M_l$. Split each such walk into simple cycles and immediate
reversals by repeatedly extracting a shortest closed segment.
The return map is a product of conjugates of the resulting maps.
Its support size is at most the sum of their support sizes.
For $d_x>0$ some simple cycle moves at least $d_x/L$ points.
All its vertices are within distance $L/2$ of $x$, by following the
original closed walk in the shorter direction. Select roots in decreasing order of $d_x$, removing
all remaining candidates within distance $2L$ after each selection.
The chosen cycles are therefore vertex-disjoint. Only boundedly
many roots are removed each time and none has larger weight.
Apply Proposition~\ref{prop:strict} to the resulting disjoint cycles.
\end{proof}

\section{Adding independent permutations}\label{sec:add}

\subsection{The local law and the count}

Call the edges of $G_0$ old and write the new oriented edges as
$e=(u_e,v_e)$. For any sequence of old models tending to $\nu$, add
independent uniform permutations for these edges. The new law converges
in probability to $\theta=\Ext_k\nu$. Start with the old rooted graph
of law $\nu$. At each new incidence attach a fresh independent old
rooted graph by that edge, reserving its opposite incidence at the
new root. Continue recursively at all unused new incidences.
In particular each new edge is a bridge. Deleting one such edge,
sampled at a uniform source of its colour, gives independent sides.

Indeed, at any fixed radius $R$ only boundedly many permutation values
and old balls have to be explored. A new partner is uniform off the
already exposed list. The chance that its old $R$-ball meets one
previously visited is $O_R(1/M)$ by bounded degree. Coupling the samples
to independent uniform sheets gives the construction. The same argument
at two uniform roots gives concentration by the second moment.
It also proves continuity in $\nu$, and uniform concentration on
sufficiently small old neighbourhoods for each prescribed accuracy.
The new classes are infinite. Forgetting the last $k$ permutations
for one bound and using this concentration for the other gives
\begin{equation}\label{eq:add}
           h^\pm(\Ext_k\nu)=h^\pm(\nu)+k .
\end{equation}
Indeed the preimage of an old neighbourhood contains a neighbourhood
of $\theta$, and for the reverse comparison at least half the completions
of every sufficiently good old model belong to the desired neighbourhood.
Lemma~\ref{lem:count} applies to the resulting law even if $\nu$ has
finite components.

At $\lambda=0$ the unique law with upper exponent $r$ is the free
tree. Uniform permutations converge to it by the exploration above
starting from singleton sheets. If a nonidentity reduced word fixes
a positive fraction of roots, each such root sees a simple cycle
of bounded length, possibly a loop. Greedy packing gives $\gamma M$
vertex-disjoint cycles for some $\gamma>0$ throughout a neighbourhood.
For $m=\lfloor\gamma M\rfloor$ cycles with total length $a$, list their
vertices, lengths and oriented letters in at most
$e^{O(M)}M^a/m!$ choices, ignoring the order of the cycles.
They fix $a$ distinct permutation entries, leaving at most $M^{rM-a}$
choices. This proves a strict exponent loss. Any law other than the
free tree has such a word. In \eqref{eq:hyp} the old law $\nu$ cannot
be free. Otherwise $h^-(\eta)\ge h^+(\nu)=r-k$ would force
$\eta$ to be free as well, contradicting the strict return gain. Thus
\eqref{eq:compact} and \eqref{eq:add} settle this case.

\subsection{Magnetizations at a cut}\label{sec:positivity}

We prove the pressure comparison independently of $\lambda$. By reversing
all spins assume $H\ge0$. Write $t_e=\tanh J_e$. For now use the common
field $H<h\le H+1$ and replace the new couplings by
$\atanh(s t_e)$, $1/2\le s<1$. Leave the old couplings unchanged.

We record the elementary positivity facts used below. At nonnegative
fields, means of spin products are nonnegative and nondecreasing in all
couplings and fields. Nonnegativity follows by the power series expansion
and parity. For covariances of products use two independent samples
$\sigma,\tau$. The covariance is half the mean of the product of the
two differences. With $x=(\sigma+\tau)/2$, $y=(\sigma-\tau)/2$ each
difference expands with nonnegative coefficients in $x,y$, as does
the exponential with exponent
$2\sum J_{ij}(x_ix_j+y_iy_j)+2\sum h_i x_i$. The single-site sums of
all monomials are nonnegative by parity. Differentiation now gives
monotonicity. We also need positive association of increasing functions,
valid even for signed fields. Update the sites cyclically by heat bath
from the all-minus state, taking the plus spin for sufficiently large
uniform random input. At any time all spins are increasing functions
of independent inputs. Association follows by conditioning one variable
at a time, then taking the finite-state equilibrium limit.
The same updates show monotonicity in boundary spins.

Delete one new edge of colour $e$ in the limiting graph, expanded back
into the original vertices of $G$. Write $a_e(s,h),b_e(s,h)$ for the
magnetizations at its source and target after deletion, defined by
limits on free finite balls. Lemma~\ref{lem:local} gives these limits,
and convergence in distribution from uniform edges of finite models.
By monotonicity the two independent random variables
\begin{equation}\label{eq:star}
 a_e^*=\lim_{s\uparrow1}\lim_{h\downarrow H}a_e(s,h),\qquad
 b_e^*=\lim_{s\uparrow1}\lim_{h\downarrow H}b_e(s,h)
\end{equation}
exist on the same underlying random graph. No uniqueness assumption
on the Gibbs measure at $H=0$ is involved.

\begin{lemma}\label{lem:both}
If $\nu$ gives positive mass to old orbits of size at least two,
then $a_e^*$ is constant almost surely if and only if $b_e^*$ is.
\end{lemma}

\begin{proof}
Suppose $a_e^*$ fluctuates. With positive probability the target
component contains another copy of $v_e$ at bounded distance by old
edges alone. Indeed some old letter moves the sheet, and the spanning
tree connects the required sites. Select such a site and a shortest
old path using only the old component. At the selected site another
incoming edge of colour $e$ leads to a fresh branch. Summing that branch
adds the field $\atanh(s t_e a_e(s,h))$ there, with an independent copy
of the source magnetization.

Compare two independent choices of this branch with the rest fixed.
The response at the target to the added field is a two-spin covariance
bounded below by a positive constant. To see this on finite balls,
condition on the exterior of the selected path. It has no chord, since
new edges are bridges and the old path is shortest. The conditional
two-spin table is a transfer matrix product with positive determinant.
Compactness gives a uniform positive covariance for the bounded path
lengths and bounded effective fields. The conditional means are
increasing in the exterior, so association retains the bound after
averaging. Pass to the infinite balls. The absolute magnetization
difference at the target is thus at least a fixed positive multiple of
the source difference, since the field map has derivative at least
$t_e/2$. The bound survives \eqref{eq:star}. The two independent
branches differ with positive probability in that limit. Thus the
target also fluctuates. Reversing the edge proves the converse.
\end{proof}

\subsection{Rewiring when a magnetization fluctuates}

\begin{proposition}\label{prop:switch}
Suppose the hypothesis of Lemma~\ref{lem:both} holds and some $a_e^*$
is nonconstant. There is a law $\xi\in\X_r^\infty$ projecting to $\nu$
with $h^+(\xi)=h^+(\nu)+k$ and $p(\xi)>p(\theta)$.
For $\lambda>0$ a neighbourhood of $\theta$ is exponentially unlikely
on the scale $M\log M$ in either ensemble.
\end{proposition}

\begin{proof}
Choose $l_a<u_a$, $l_b<u_b$ such that both intervals have positive
probability strictly to either side under their respective laws
in \eqref{eq:star}. By independence we can choose $\rho>0$ so that
each of the two groups
\[
          a<l_a,\ b>u_b,\qquad a>u_a,\ b<l_b
\]
contains at least $\rho M$ edges of colour $e$ in sufficiently good
finite approximations to $\theta$. Here $a,b$ are the two means
with only the indicated edge deleted. This holds for all $s$ close
enough to one and then $h$ close enough to $H$ from above, by the
open-set lower bound for convergence in distribution. For fixed such
parameters the sum of the single-deletion endpoint covariances is
$o(M)$ along approximations, since distances after deletion tend to
infinity in probability and Lemma~\ref{lem:local} applies.

Delete each edge of this colour independently with probability
$\alpha$. Let $D$ be the total drop at deleted endpoints from their
single-deletion means to their means after all deletions.
To obtain $\E D\le\eps\alpha M$, we choose the parameters in the
order $\eps,s_0,\alpha,s,h$ and then take $M$ large.
Indeed, condition on deletion of one edge. As a function of the
hyperbolic tangent $v$ at any other edge, an endpoint mean is increasing
and has the form $f(v)=(A+Bv)/(1+Cv)$, where $C\in[0,1]$ is the spin
product mean at zero coupling on that edge. Hence
\[
 \alpha f(0)+(1-\alpha)f(s t_e)
       = f\left(\frac{(1-\alpha)s t_e}{1+\alpha C s t_e}\right)
       \ge f(s_0 t_e)
 \quad\text{if}\quad s_0\le\frac{(1-\alpha)s}{1+\alpha s t_e}.
\]
Apply this successively and decrease the other new colours to $s_0$
as well. The limiting upper bound for $\E D/(\alpha M)$ is
\[
     \E[a_e(s,h)+b_e(s,h)-a_e(s_0,h)-b_e(s_0,h)].
\]
By \eqref{eq:star} choose $s_0<1$ so that this difference in the
successive limits $h\downarrow H$, $s\uparrow1$ is below $\eps/2$.
Fix $\alpha>0$ small enough for the displayed condition to hold
for all $s$ near one. The bound follows for $s$ close to one,
then $h$ close to $H$ from above, and sufficiently good large models.

By concentration of the two deletion counts and Markov's inequality,
some deletion has $D\le4\eps\alpha M$ and at least $\rho\alpha M/2$
deleted edges in each group. Choose $m=\lfloor\rho\alpha M/20\rfloor$
in each, pair them by increasing source labels within each group,
and interchange the two targets in each pair. Restore all the
other deleted edges unchanged.

For both restorations start from the common cut system in which
\emph{all} edges chosen for random deletion are absent, including
those that will be restored unchanged. A restored edge $ij$ adds, apart from the common log cosh term,
$\log(1+s t_e\langle\sigma_i\sigma_j\rangle)$.
For the input, monotonicity bounds the product mean by its value with
just this edge deleted. Thus using $L(a,b)=\log(1+s t_e ab)$ gives an
upper bound up to the sum of the single-deletion covariances.
For the output, association and monotonicity give a lower bound using
the means in the common cut system. Replacing them by the original
single-deletion means in their new pairs costs at most $D$, since
$L$ is separately $1$-Lipschitz on $[0,1]^2$. The edges of the colour
are vertex-disjoint in the actual cover. Now
$\partial_a\partial_b L=s t_e/(1+s t_e ab)^2\ge t_e/8$,
so the gain in log partition function is at least
\[
             m\,t_e (u_a-l_a)(u_b-l_b)/8-4\eps\alpha M-o(M).
\]
Put $\kappa=\rho t_e(u_a-l_a)(u_b-l_b)/320$. Since
$m/(\alpha M)\to\rho/20$, choosing $4\eps<\kappa$ at the outset
gives a gain of at least $\alpha\kappa$ per sheet for large $M$.
Returning to the target parameters costs each system at most
$|V(G)|(h-H)+\sum_{e\ {\rm new}}(J_e-\atanh(s t_e))$ per sheet.
For fixed $\alpha$ choose $s,h$ so this is below $\alpha\kappa/4$.
All strict estimates hold throughout a fixed neighbourhood for large
$M$, since otherwise a sequence tending to $\theta$ would violate
them. In particular the single-deletion averages bounding
$\E D/(\alpha M)$ are locally continuous at fixed $s,s_0,h$ by
Lemma~\ref{lem:local}.

For any sufficiently good old tuple at least half of its $(M!)^k$
completions are suitable inputs. Make one choice per input. The two
source sets determine the inverse switch, so multiplicity is at most
$3^M$. Discard outputs where the changed permutation has more than
$\gamma M$ cycles. Their fraction, even counting this multiplicity, is
at most $e^{O(M)}M^{-\gamma M}$, since a uniform permutation with
$N$ cycles satisfies $\E M^N=\binom{2M-1}{M}\le4^M$ by insertion.
Join its cycles into one by changing one image on each cycle.
The changed positions determine the inverse by closing the resulting
paths separately. Multiplicity is at most $2^M$ and pressure loss at
most $2J_e\gamma$ per sheet. By choosing $\gamma$ small and the input
neighbourhood narrow we obtain, for some $\Delta>0$, at least
$(M!)^k e^{-O(M)}$ transitive outputs per old tuple, each of pressure
at least $p(\theta)+\Delta$.

Now shrink the neighbourhood of $\theta$ so that the pressure is
at most $p(\theta)+\Delta/2$ and its projection falls inside the
old neighbourhood just fixed. This is possible by continuity of
both maps.
There are at most $(M!)^k$ inputs per old tuple. Comparing the total
weights over each old tuple proves exponential exclusion.
Finally take shrinking old neighbourhoods and a subsequence realizing
the upper count of $\nu$. Some accumulation law of the outputs has
upper exponent at least $h^+(\nu)+k$. Otherwise finitely many
neighbourhoods of strictly smaller upper count would cover the compact
set of accumulation laws, hence eventually all outputs, a contradiction.
Forgetting the new letters gives the reverse bound. The pressure gap
persists by continuity.
\end{proof}

\subsection{When all endpoint magnetizations are constant}

For an old $M$-sheeted cover $A$ write $W_A$ for its spin weight
at field $h$. Let $U$ be the set of base vertices incident to new
edges. Use as coordinates the sites $i$ over $U$, and set
\[
 S_A(y)=\max_{\mu:\,\E_\mu\sigma_i=y_i\ (i\text{ over }U)}
           \{\mathsf H(\mu)+\E_\mu\log W_A\}.
\]
For a completion $X$ take the entire old cover as one block in
\eqref{eq:block}. With $F_{e,s}$ given by \eqref{eq:edge} for
the new coupling, this yields
\begin{equation}\label{eq:constrained}
 \cB(X)=\max_y\left\{S_A(y)+
         \sum_{e\ {\rm new}}\sum_{ij\ {\rm over}\ e} F_{e,s}(y_i,y_j)\right\}.
\end{equation}

\begin{lemma}\label{lem:means}
Fix $s,h$ as above. Along any convergent sequence with all new edges
bridges in the limit, every optimizer $y^X$ satisfies
\[
        \sum_{i\ {\rm over}\ U}|y_i^X-\langle\sigma_i\rangle_X|=o(M).
\]
\end{lemma}

\begin{proof}
Perturb the field by $\delta_0 f_i$ where $f_i$ is the sign of the indicated
difference, extended by zero, and $0<\delta_0<h/2$. Using the same block
distribution, the variational value increases by at least
$\delta_0\sum f_i y_i^X$. The true log partition function changes by
$\delta_0\sum f_i\langle\sigma_i\rangle_X+O_h(M\delta_0^2)$. Indeed the second
derivative is a variance, at most that in the all-ones direction
by nonnegativity of spin covariances. Subtract $h/4$ at all sites
and expand in the activity of this common field as in
Lemma~\ref{lem:local}. The latter derivative is bounded by
$4|V(G)|M\sum_{j\ge1}j e^{-jh/2}$. Apply \eqref{eq:bridgeapprox}
to both field profiles, divide by $M\delta_0$, and let $M\to\infty$ and
then $\delta_0\downarrow0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
Assume $\lambda>0$. The return gain implies positive probability
of a nonsingleton old orbit. Proposition~\ref{prop:switch} settles
the case of fluctuating means. Suppose all variables in
\eqref{eq:star} are constant. In the local limit the full means at
the two endpoints of a new edge are
\[
             \frac{a+s t_e b}{1+s t_e ab},\qquad
             \frac{b+s t_e a}{1+s t_e ab},
\]
where $a,b$ are the cut means. This follows by restoring the edge
and using the vanishing of the cut covariance. For each $v\in U$
the full mean thus tends in the order of \eqref{eq:star} to a constant
$m_v$. All incidences at $v$ give the same distribution before the
limits since each samples a uniform site over $v$. The constants are
uniformly interior to $[-1,1]$ by conditioning on the adjacent spins.

Choose completions $X_l,Y_l$ of $A_l,B_l$ converging to
$\theta,\Ext_k\eta$ respectively. They need not cover one another.
Write $n_l$ for the degree of $B_l$, $M_l=d_l n_l$ as in
Corollary~\ref{cor:strict}. Use $y^0_i=m_v$ on every site over $v$
in either system. For optimizers on $X_l$, Lemma~\ref{lem:means},
local convergence at positive field and bounded convergence yield
\begin{equation}\label{eq:constant}
 \lim_{s\uparrow1}\lim_{h\downarrow H}\limsup_l
          M_l^{-1}\sum_i |y^{X_l}_i-y^0_i|=0 .
\end{equation}

On $B=B_l$ realize the prescribed means with auxiliary fields $\zeta_i$
supported over $U$. Minimize
$\log Z_B(h+\zeta)-\sum_i \zeta_i y_i^0$. This is coercive since the term
with each indicated spin aligned with $\zeta_i$ gives a lower bound
$\sum_i (1-|y_i^0|)|\zeta_i|-O(n_l)$. Differentiation gives the prescribed
means, and conditioning on neighbours bounds
$|h+\zeta_i-\atanh y_i^0|$ by the incident coupling sum.
The minimum equals $S_B(y^0)$ by the Gibbs variational formula,
which follows by subtracting relative entropy from $\log Z_B$.
Pull these fields back to $A=A_l$. The upper bound from the same
formula and Corollary~\ref{cor:strict} give, for every $y$,
\begin{align*}
 S_A(y)&\le \log Z_A(h+\pi_l^*\zeta)-\sum_i(\pi_l^*\zeta)_i y_i\\
       &\le d_l S_B(y^0)-\delta M_l+K\sum_i|y_i-y_i^0|.
\end{align*}
Both $K$ and $\delta>0$ are uniform in $l,s,h$.
The possibly signed fields occur only in this comparison of old covers.

In \eqref{eq:constrained} use the optimizer upstairs and the test
vector $y^0$ downstairs. At $y^0$ the edge sums agree per sheet
regardless of the wiring. Their normalized error upstairs tends to
zero in \eqref{eq:constant} by uniform continuity on the compact
parameter domain and bounded degree. Apply \eqref{eq:bridgeapprox}
at each fixed $s,h$, then take the indicated limits. The true pressures
are uniformly Lipschitz in the fields and couplings per sheet. Thus
\begin{equation}\label{eq:constantgain}
                   p(\Ext_k\eta)\ge p(\theta)+\delta .
\end{equation}
By \eqref{eq:hyp} and \eqref{eq:add} the lower exponent of this
competitor is at least the upper exponent of $\theta$. Both laws
have infinite classes. The upper estimate \eqref{eq:compact} on a
small closed neighbourhood and the open-set lower estimate at the
competitor prove the stated probability bound in both ensembles.
The strict variational inequality follows as well.
\end{proof}

\section{Equal invariants and strictly different pressures}\label{sec:examples}

\subsection{The old components}

We give the details for the family in Theorem~\ref{thm:C}, allowing
some further components. Write $U_{j,b}$ for \eqref{eq:layer}, and
let $\chi:\Lambda\to\Z$ send each standard generator to $1$.
Keep the layers and replace the group and the generators by their
images under $\chi$ to obtain $Q_d$. We also allow images under
$(\varphi,\chi)$ where $\varphi$ maps to a finite group.
These last groups have a finite kernel over $\Z$. Other permitted
components are the two lines (one letter translates by one and
the other is the identity) and the singleton. Let $\nu$ be any
countable mixture of these types with positive mass on at least
one $U_{j,b}$. Denote its total mass on infinite orbits by $u$.

\begin{lemma}\label{lem:layers}
The old law is finitely approximable, with $h^-=h^+=C=u$,
$\beta_0=1-u$, $\beta_1=0$. For $j\ge2$ one has
\begin{equation}\label{eq:values}
           \beta_j=\sum_{b\ge2}\nu(U_{j,b})\,\frac{(b-1)^j}{jb+1},
\end{equation}
where the weights include all orders of the generators.
\end{lemma}

\begin{proof}
To separate a ball in a free factor, extend the partial generator
translations on a larger finite ball to permutations of that ball.
Reduced words of the chosen lengths move the identity. Products of
these finite images give finite quotients separating arbitrarily
large balls in $\Lambda$. The other infinite types admit finite
models by reducing the integer coordinate modulo growing integers.
Take disjoint unions in the desired proportions, first truncating
the mixture. The laws are invariant since right translations preserve
the marked directions of the edges and the root layer is uniform.

In a layered component the fixed points of $Y$ identify layer zero.
On it the words $X^{-i}YX^i$ act by the group generators (words act
from right to left). This is a free pmp action up to null sets because
independent diffuse marks distinguish the vertices. The marks in
the $d$ layers at each group element give an independent vector mark.
For $\Lambda$ keep one generator $s$ of the first factor everywhere.
Keep each generator of the other factors on a set of arbitrarily small
positive measure. Almost every $s$-orbit meets each such set by mixing
of the independent marks under this infinite-order shift, first on
cylinders and then by approximation. Commutation recovers all the
omitted edges. Using a generator of the second factor now recovers
the remaining first-factor generators in the same manner.
For a finite kernel over $\Z$ connect each kernel orbit to its least
marked point by a star. Join the representatives of consecutive
orbits by a single edge. This is a treeing of cost one, since a
kernel of order $f$ requires cost $1-1/f$ for the stars and $1/f$
for the line. In all cases use $d-1$ of the $X$-steps over each
group element to join the layers, at cost $(d-1)/d$, and add the
layer-zero graphing at cost at most $(1+\eps)/d$. The lines and
singleton are immediate.

The types can be separated by invariant sets of rooted Schreier
graphs, forgetting only the $[0,1]$ marks and retaining colours
and directions. Merge isomorphic types. Thus $C\le u$. The reverse bound
and both counts follow from Lemma~\ref{lem:count}.
For the product group, the free-action formula
\cite[Corollary 3.16]{G2} gives the group Betti numbers on layer zero.
The cellular complex of each free tree has dimension one in degree
zero and $b$ in degree one per fundamental domain, with dense boundary
range since there are no nonzero square-summable constants. Its harmonic
dimension is $b-1$ in degree one alone. On the product of trees the
Laplacian in each multidegree is the sum of the factor Laplacians,
by cancellation of the mixed boundary terms. Positivity makes its
kernel the tensor product of their kernels and the traces multiply.
Only degree $j$ contributes, with value $(b-1)^j$. Restriction to
layer zero multiplies the normalized value there by $1/d$ to give
the full value \cite[Theorem 5.3]{G2}. The other types follow by
\eqref{eq:treebetti} using the indicated treeings.
An invariant partition gives the weighted sum by decomposing the
trace. In a countable partition one may do this first at bounded
scales in the exhaustion formula, using dominated convergence at
fixed starting scale and then monotone convergence.
\end{proof}

Choose one positive-weight $U_{j,b}$ and replace it by $Q_d$.
Call the resulting law $\eta$. There is a strict return gain for
\[
            w=(X^{-i}YX^i)(X^{-i'}YX^{i'})^{-1},
       \qquad 0<i<i'<d .
\]
At layer zero the word now returns, and no old return is lost.
The two generator supports are unchanged.
For finite paired models use the image of
$(\varphi_l,\chi\bmod l)$ above $\Z/l\Z$, with $\varphi_l$
separating balls of growing radius, and the same layers on both.
The projection is equivariant with constant fibre size.
For other types take that many copies of the same finite approximation
upstairs. Choose the downstairs multiplicities to approach the given
weights in successive finite truncations. Equivariance gives a covering
map after expanding each sheet to the spanning tree of $G_0$.
Lemma~\ref{lem:layers} verifies the entropy condition, proving the
exclusion in Theorem~\ref{thm:C} by Theorem~\ref{thm:B}.

\subsection{New edges in a law attaining the upper count}

\begin{lemma}\label{lem:full}
Suppose a law $\zeta\in\X_{2+k}$ projects onto a mixture of the above
types, with total mass $u$ on infinite old orbits, and $h^+(\zeta)=u+k$.
Then all the new edges are bridges almost surely,
\[
       h^-(\zeta)=h^+(\zeta)=C(\zeta)=u+k,\qquad
       \beta_0(\zeta)=0,\qquad \beta_1(\zeta)=u+k-1 .
\]
All higher Betti numbers equal those of its old projection.
\end{lemma}

\begin{proof}
Let $S$ be the old subrelation on the full marked space.
Forgetting the new edges and retaining the marks on the old component
maps each $S$-class bijectively to its corresponding old class, since
the marks separate vertices. Pull back an old graphing, expressed by
partial words. Thus $\cost(S)\le u$, and adjoining the new letters
gives
\[
                    u+k\le C(\zeta)\le \cost(S)+k\le u+k.
\]
If any new edge failed to be a bridge with positive probability,
one new colour would admit detours of length at most $L$ at a
positive fraction of sources, for some $L$. Delete such arrows when
the source mark is least in its ball of radius $L+2$. The saving is
positive by the independent marks. The chosen sources are separated
so no detour uses a deleted arrow. This includes loops and parallel
edges. Together with the pulled-back graphing this contradicts the
cost equality. Root invariance excludes all such edges almost surely.
In particular the new letters move every root and their orbits are
infinite almost surely.

For the lower count fix a finite approximation on $m$ sheets, with
$c_m$ old components. Replicate the old tuple $N$ times and take its
distinct simultaneous conjugates. For each conjugate fix one labelling
by the copies. Match the copies independently along every new arrow
of the original model. The number of different tuples obtained is at least
\[
                    \frac{(mN)!}{(Nc_m)!\,m^{Nc_m}}\,(N!)^{km}.
\]
At any fixed radius the proportion of balls preserved under every choice
tends to one as $m$ grows, by the bridge argument of
\eqref{eq:bridgeapprox}. Fill a remainder of size less than $m$.
The lower exponent is at least $1-c_m/m+k$ for the prescribed
neighbourhood once the approximation is sufficiently good. Now
$c_m/m\to1-u$.

Apply the flag complexes $K_m,L_m$ of Section~\ref{sec:split}
directly on sheets, taking the old relation $S$ and attaching
the new arrows as bridges. The same diagonal argument identifies
all higher Betti numbers with those of the old projection, even
when infinite. In degree one the chain dimension increases by $k$, while the closed
range of the boundary has dimension $u$ before and one after, since
its orthogonal complement consists of square-summable functions
constant on components. The kernel of the map from cycles at $m$
to reduced homology at $n$ is
$\ker\partial_{1,m}\cap\overline{\operatorname{im}\partial_{2,n}}$.
It is supported on old edges and unchanged. Subtracting dimensions
at finite scales gives
\[
       D_1(L;m,n)=D_1(K;m,n)+k-(1-u).
\]
The projection to the old class also preserves the dimensions
for $K_m$ in degree one, by the same classwise bijection.
Taking the two limits proves the lemma.
\end{proof}

\subsection{Restoring the lost higher dimension}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:C}]
Equation~\eqref{eq:add} and Lemma~\ref{lem:full} apply to $\theta$.
If a cut magnetization fluctuates, the law $\xi$ of
Proposition~\ref{prop:switch} has the same old projection and also
satisfies Lemma~\ref{lem:full}. It therefore has every required
invariant and a strict pressure gain.

Otherwise \eqref{eq:constantgain} improves pressure but the quotient
loses $v=(b-1)^j/d$ in degree $j$ within the chosen component.
Write $y_d=1-1/d$. For a large $b'>b$ let $d'=jb'+1$ and replace
the indicated $Q_d$ in $\eta$ by
\[
       (1-\eps_1-\eps_2) Q_d+\eps_1 U_{j,b'}+\eps_2 L_X,
       \qquad
       \eps_1=\frac{v d'}{(b'-1)^j},\qquad
       \eps_2=\eps_1\,\frac{y_{d'}-y_d}{y_d},
\]
where on $L_X$ only $X$ translates. These coefficients are admissible
since $j\ge2$ and both $\eps_i$ tend to zero. The $X$ support stays
one on this component and the $Y$ support returns exactly to $y_d$.
Equation~\eqref{eq:values} restores precisely the lost dimension,
with all other degrees unchanged. Take $\xi$ to be the independent
extension of the amended mixture. By continuity of $\Ext_k$ and $p$,
the strict pressure gain survives for sufficiently large $b'$.
Equations \eqref{eq:add} and Lemma~\ref{lem:full} finish the proof.
\end{proof}

\begin{example}[Three letters with a common factor]
Suppose removing a spanning-tree edge separates the tree into parts
$L,R$, and all three non-tree edges point from $L$ to $R$ with
permutations $z,Xz,Yz$. Let $(X,Y)$ have the old law above and let
$z$ be the independent new permutation. Relabel the sheets on $L$
by $a\mapsto za$, leaving $R$ unchanged. The three matchings become
$1,X,Y$ and the removed tree edge, read from $R$ to $L$, becomes
$z$. Exchange it with the first of the three edges. This change is
bijective at finite size and invertible by words on local laws.
It preserves pressure and the marked root relation. Thus exclusion
holds also in these original coordinates, for example on four
internally disjoint paths between two vertices. Individual supports
need not be invariant under a change of spanning tree.

For three triangles meeting at a single vertex the tree exchange
is unavailable. Instead take the single type $U_{2,2}$ and write
$a=z$, $b=Xz$, $c=Yz$. The word map is invertible and preserves
the marked relation, so $\beta_2=1/5$. Each of $a,b,c$ moves every
root almost surely, since $z$ crosses into a different old component.
But $(ba^{-1})^5=1$ gives a closed non-backtracking walk without
loops, hence a short simple cycle within distance ten of every root.
Root invariance gives positive probability of lying on such a cycle.
Theorem~\ref{thm:A} and \eqref{eq:strict} exclude this prescription
for every tilt.
\end{example}

\subsection{The general vanishing conjecture}

\begin{conjecture}\label{conj:vanish}
For every finite connected simple base of positive cycle rank and
every choice of parameters in \eqref{eq:tilt}, every maximizing law
on $\X_r^\infty$ and almost surely every law under each subsequential
limit of the tilted empirical law has $\beta_j=0$ for all $j\ge2$.
\end{conjecture}

The two assertions are separate because the upper and lower counts
are not known to coincide in general. Theorem~\ref{thm:A} and
Theorem~\ref{thm:rank} give treeability, a sufficient condition.
The square phase of Section~\ref{sec:square} shows why the absence
of cycles after deleting fixed-point loops would be too much to ask,
even for an actual selected law. Theorem~\ref{thm:B} uses independent
new permutations and a quotient of the old models. An arbitrary law
with positive higher Betti numbers need not come with either.

One concrete case left open is $K_4$ at zero field with uniform
coupling $t=\tanh J$ outside the weak-coupling range. By
Theorem~\ref{thm:bridges} we need only consider
$\lambda\log(1+t\tanh^2(2J))\ge1$. With unequal couplings, even
one certified bridge colour confines any higher homology to a
diamond. The bridge argument does not show that the restricted law is selected
by the Ising model on that diamond alone.

\end{document}